\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[textwidth=6in,textheight=8.45in,centering]{geometry}
\usepackage{xcolor}
\definecolor{sea}{RGB}{12,74,92}
\usepackage[colorlinks=true,allcolors=sea,bookmarksnumbered=true,pdfauthor={David Ganz},pdftitle={Plane cuts and finite witnesses for the sharp Lieb-Oxford constant}]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem*{mainthm}{Main theorem}
\numberwithin{equation}{section}
\title{\color{sea}\bfseries Plane cuts and finite witnesses for the sharp Lieb--Oxford constant}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We give a finite table formula for the sharp three-dimensional
Lieb--Oxford constant. At each dyadic precision $e$ the formula produces
a rational $A(e)$ and a symmetric law of exactly $3(20000/e)^3$ particles.
For this law the ratio of the Coulomb energy gain to $\int\rho^{4/3}$ lies between
$A(e)-2e$ and $A(e)+5e$, and the upper bound holds at
every particle number. The resulting nonnegative rational series gives
an alternative to the series of Zhang and Yang. Our proof stops
Poisson plane partitions according to expected mass. In the discrete
problem, single-particle exchanges supply the missing diagonal in a
geometric cut identity. The identity controls the largest row before
rational approximation and gives a fixed-particle error of order
$N^{-1/3}$. A second localization estimate gives
$\limsup N^{1/3}(C-C_N)\le 3(16\pi)^{1/3}/4$ for the gap between
the universal and fixed-count suprema. We prove sharp count bounds
for softened reciprocal cut costs and construct smooth antisymmetric
witnesses with quantitative control of kinetic energy.
\end{abstract}



\clearpage
\tableofcontents

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
How much energy can correlations save if the mean density is held
fixed? For a Coulomb gas the gain compares a continuum energy with
the expected energy of the distinct pairs in a configuration. The
two terms can each be large relative to the scale of their difference.
A useful finite model has to preserve precisely this difference.
Discarding distant interactions or rounding particle positions without
an estimate on the loss can change the answer.

There is a second difficulty. A finite region cut out of an $N$-particle
system has a random number of particles. If the region has expected
mass ten, it may contain a million particles with positive probability.
An upper bound on its mean therefore does little by itself to make a
finite search possible. We handle this issue after spatial
discretization. We retain all the configurations, redistribute particles
between them at fixed mean occupations, then approximate the weights.

The underlying question is the sharp constant in the inequality of
Lieb and Oxford \cite{LO}. We use the normalization of
Lewin, Lieb and Seiringer \cite{LLS} and of the universal problem in
\cite{Atlas}. Our answer takes the form of an exact computable real.
Each partial sum has an explicit error bound. Every strict underestimate
can be refuted by a fixed-count probability law with a finite description.
The enumeration is far too large to improve available numerical bounds.
We make no identification with a lattice energy, and do not assert that
a finite number of particles attains the universal supremum.

\subsection*{The statement}
For a random finite configuration of points $x_i$ with intensity density $\rho$ in three dimensions put

\[
 m=\int\rho,\qquad J=\int\rho^{4/3},\qquad G=D-V,
\]
\[
 D=\frac12\iint\frac{\rho(x)\rho(y)}{|x-y|}\,dx\,dy,\qquad
 V=\mathbb E\sum_{i<j}|x_i-x_j|^{-1}.
\]

We work with finite terms. The intensity is the expected counting measure, so for a symmetric law with $N$ particles it is $N$ times the one-particle marginal. Let $C$ denote the least constant in $G\le CJ$ simultaneously for all such fixed numbers $N\ge1$. Allowing a random particle number during the proof is important. We return to fixed particle number in Section~\ref{main6}.

\begin{mainthm} Define $A(e)$ by the finite rational rule in Section~\ref{main1}. For $e=2^{-p}$, $p\ge1$,

\[
 A(e)-2e\ \le\ C\ \le\ A(e)+5e. \tag{1}\label{principal}
\]

In particular set $b_0=0$ and

\[
 b_p=\max\{b_{p-1}, A(2^{-p})-2^{1-p}\}.
\]

The series is

\[
 \boxed{\displaystyle C=\sum_{p=1}^{\infty}(b_p-b_{p-1})},
 \qquad 0\le C-b_p\le 7\cdot 2^{-p}.
\]

For every $p$ we give a symmetric law with exactly $T=3(20000/e)^3$ particles and ratio $G/J\ge A(e)-2e\ge C-7e$. In particular the best ratio $C_N$ with exactly $N$ particles satisfies $C-C_N=O(N^{-1/3})$. All precision statements concern absolute error.\end{mainthm}

\subsection*{Quantitative consequences}

Two estimates describe the size and regularity of the witnesses.
For the supremum $C_N$ at exactly $N$ particles put
\[
 k_N=1+\left\lfloor N+\frac32-\frac12\sqrt{8N+9}\right\rfloor .
\]
Sections~\ref{Zsection}--\ref{strictsec} give
\[
 0\le C-C_N\le \frac34(16\pi)^{1/3} k_N^{-1/3}.
\]
The dependence on $N$ enters twice, through a stopping rule for
the intensity mass and through the largest count permitted by an
optimal two-configuration exchange. In particular the coefficient in
the bound for $\limsup N^{1/3}(C-C_N)$ is less than $2.77$.
The exponent is an upper estimate on the gap. The sharpness of the
row cap for the larger class of cut metrics in
Sections~\ref{Xsec:counts} and~\ref{Xsec:sharp} does not establish
its optimality as an exponent for this gap.

For a normalized real wave function $\Psi$ let $G_\Psi,J_\Psi$
refer to the law with density $|\Psi|^2$ and let $\mathcal K$ be
its squared gradient norm. At the particle count in the main theorem
we can take $\Psi$ smooth, compactly supported and antisymmetric
with
\[
 \frac{G_\Psi}{J_\Psi}\ge C-7e,\qquad
 \frac{\mathcal K(\Psi)}{J_\Psi^2}=O(e^{-17/2}).
\]
Theorem~\ref{Ythm:table} proves this with explicit constants.
The construction perturbs the intensity. Its use here is possible
because the universal problem ranges over intensities. We keep
this argument separate from the finite arithmetic in
Section~\ref{arith}, which suffices to determine the value.

\subsection*{Relation to earlier work}

The central comparison is with Zhang and Yang \cite{ZY}. Their
Theorem~1 already expresses the same constant by an effective rational
series. With a grid parameter $R$, their one-sided error is at most
$64R^{-2/15}$. Their Corollary~4 gives $C-C_N=O(N^{-2/9})$.
Both constructions use a bound on the expected number in a local
problem and ultimately put unused particles far away. Here we
use random planes, a finite exchange at fixed column totals, and
two independent spherical displacements to deal with the singular
cost. The case of two particles assigned to the same site explains
why an additional kind of cut is needed.

There is also a short route to the exponent $1/3$ from earlier
results. Proposition~3 of \cite{ZY} gives an error $12(2/M)^{1/3}$
on passing to mean mass at most $M$. The grand-canonical support
theorem of Di Marino, Lewin and Nenna \cite[Theorem 3.15]{DLN}
bounds the largest count in a Coulomb minimizer of that intensity
by $m+O(\sqrt m+1)$ at mass $m$. The direct energy and density cost
stay fixed in this minimization. For example one can take $M=N/2$
for all sufficiently large $N$ and fill the remaining slots diffusely.
On bounded supports this last step is the padding argument below,
with the size of the extra cube tending to infinity. One first
restricts to bounded supports by exhaustion if necessary.
Thus the exponent alone should not be read as a priority claim.
The finite proof gives an explicit construction and controls every
denominator in the search. Our later continuous estimate gives a
smaller coefficient without passing through tables.

The starting points for localization are the molecular estimate of
Graf and Schenker \cite{GS} and the passage to local particle laws in
Lewin, Lieb and Seiringer \cite[Section~\ref{main4}]{UEG}. A stationary partition
has a useful feature in this problem. Its probability of keeping a
pair together depends only on the displacement, while the partition
itself restricts particles and the intensity by exactly the same
indicator. For random planes the complementary interaction has a
positive quadratic form with an explicitly bounded diagonal. The
proof below constructs everything in a bounded ball, so no general
existence theory for infinite tessellations is needed.

The size of the best universal bound is a separate numerical issue.
The estimates of \cite{LLS} and the ion-sphere comparison of
P\'alsson \cite{Pal} give context for that question. Further work on
screening, charge levels and formal verification includes
\cite{Li,Petkov,Kolli}. We use no decimal estimates or computational
certificates from these works. A second distinction concerns the
choice of density. A uniform background singles out the uniform
electron gas and Jellium problems \cite{UEG,Csir}. Optimizing over
all densities is a further step which the present formula keeps
explicit. For fixed count, Rosenzweig \cite{ZRos} proves strict
increase and existence of optimizers in the regime including the
Coulomb interaction. Our estimates only need monotonicity, for which
we include a proof.

The plane calculation was outlined in \cite[p.~146]{Domain}.
Two issues left there are the loss at close pairs and the passage
back to a specified number of particles. Both involve the direction
of approximation. In the upper estimate we can afford to underestimate
the pair energy but must retain the direct energy. In constructing a
law we need the opposite comparisons. A related distinction between
approximating an extremal value and selecting objects realizing that
value occurs in the control problem of \cite{Wits}. In the present
problem the witness may change with every precision. There is no
compactness claim for that sequence at increasing count.

\subsection*{How the two estimates fit together}
In the next six sections every parameter is fixed by the requested
error before the input law is examined. The upper estimate proves
that no law can have a gain too far above the table maximum.
The lower estimate starts with a maximizing table, which need not
have arisen from any particular law. The following accounting uses
units of $e$ times the appropriate density cost.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Upper estimate & Allowance\\
\midrule
Stopping at bounded mean mass & $1$\\
Stopping at bounded diameter & $1$\\
Replacing the direct kernel on the grid & $1$\\
Approximating mixture weights & $1/4$\\
Outward rounding in the quotient & $1$\\
\midrule
Total charged & $17/4$\\
\bottomrule
\end{tabular}
\end{center}
The advertised $5$ leaves room in the upper bound. The lower
estimate uses $1/2$ for loss of direct energy and $3/4$ for the
extra pair energy. Padding costs less than the remaining $3/4$.
The positive difference will be useful when regularizing the law.

After the proof we give explicit arithmetic bounds, examine more
general finite exchanges, return to the localization problem for
Riesz kernels and construct smooth wave functions. The main
computation of $C$ is independent of those extensions.

\section{The finite rational rule}\label{main1}

Use the following parameters, with ceilings as indicated.

\[
\begin{aligned}
 K&=(20000/e)^3, & L&=1024K/e,\\
 \eta&=(e/8)^2, & h&= e\eta/(16K),\\
 n&=\lceil 2L/h\rceil, & s&=n^3,\\
 \ell&=L/n, & T&=3K,\\
 m_0&=(e/3)^3,\\
 H&=\left\lceil\frac{4(s+2)TKL}{he m_0^2}\right\rceil .
\end{aligned}
\]

Divide $[0,L]^3$ into $s$ equal cubes of side $\ell$ with centers $z_i$. A table has $H$ rows of $s$ nonnegative integers, each row summing to at most $T$. It specifies the uniform distribution of a random count vector $a$ by selecting a row. Write $v_i=\mathbb E a_i$ and require $0<\sum v_i\le K$. Define

\[
 c_{ij}=(|z_i-z_j|+2h)^{-1},\qquad
 J_*=\ell^{-1}\sum_i v_i^{4/3},
\]

\[
 D_*=\tfrac12\sum_{ij}c_{ij}v_i v_j,\qquad
 V_*=\tfrac12\sum_{ij}c_{ij}\mathbb E[a_i(a_j-\mathbf{1}_{i=j})],
 \qquad F=D_*-V_*.
\]

For a wholly rational rule, put $j_0=1/(LH^2)$. Round the $c_{ij}$ down in $D_*$ and up in $V_*$ to multiples of $e j_0/(4T^2)$. Denote the difference by $F^-$. Round each term $\ell^{-1}v_i^{4/3}$ up to a multiple of $e j_0/(12Ks)$ and add to give $J^+$. Integer comparisons after squaring or cubing suffice for all rounding, including equality. Discard tables with $J^+>2$. Set $A(e)$ to the largest of zero and all the remaining $F^-/J^+$. This is a bounded calculation on integers, with no optimization over real configurations. Section~\ref{arith} spells out the comparisons and the size of a sparse variant of the search.

\subsection{Energy and rounding bounds}
Here are three elementary estimates used below. For any nonnegative intensity density of finite mass and finite $J$, Young's convolution inequality and H\"older with exponents $4/3,4$ bound the part of $D$ at distances below $R$ by

\[
 \tfrac12(4\pi R)^{1/2}J^{3/2}\le 2\sqrt R\,J^{3/2}.
\]

Indeed the restricted kernel has squared $L^2$ norm $4\pi R$. The remaining part is at most $m^2/(2R)$. Taking $R=m^{4/3}/J$ for nonzero mass gives

\[
 D\le 3m^{2/3}J. \tag{2}
\]

The piecewise constant density with mass $v_i$ in cube $i$ has integral of its $4/3$ power equal to $J_*$. Since the distance from a point to its center is at most $h$, its energy dominates $D_*$. Thus $F\le 3KJ_*$. Also $J_*\ge(\sum v_i)^{4/3}/L\ge j_0$ by H\"older and the minimum nonzero mass $1/H$. The two roundings together give

\[
 0\le F-F^-\le e j_0/4,\qquad 0\le J^+-J_*\le e j_0/(12K).
\]

In particular a nonempty table with mass at most $K$ and $J_*\le1$ has

\[
 F\le (A(e)+e)J_* . \tag{3}
\]

Indeed it passes the denominator cutoff, and every positive score is bounded by $F/J_*\le3K$. Thus $A(e)\le3K$ and
\[
 F\le A(e)J^++ej_0/4
   \le A(e)J_*+ej_0/2\le(A(e)+e)J_*.
\]
The zero table satisfies (3) too, although it is excluded from the quotient.

\section{Cutting down to bounded expected mass}\label{main2}

Suppose $G\le BJ$ holds for every random particle law with bounded support, bounded particle count and expected mass at most $K$, where $B\ge0$. We show that $G\le(B+e)J$ holds for every fixed particle number. First allow any bounded particle count and take the original support inside a ball of radius $R/2$ about the origin.

\subsection{Random counts and deterministic restrictions}

We spell out the measure convention, since conditioning on the wrong
event in this argument would introduce an extra factor at every
generation. The law is a probability measure on the disjoint union of
the configuration spaces of sizes $0,\ldots,n_{\max}$. Labels can
always be symmetrized. A realization has counting measure $\mu$.
For a bounded measurable test function $f$ we have
\[
 \mathbb E\int f\,d\mu=\int f(x)\rho(x)\,dx .
\]
In particular a null set for the intensity contains no sampled
particle almost surely. A collision of two distinct labels likewise
has probability zero because $V$ is finite. Absolute continuity of
the joint law is unnecessary. We may, for example, work with a law
in which every pair of positions is deterministically related.

For a Borel set $Q$ take the pushforward under $\mu\mapsto\mu|_Q$.
It is a probability measure, including the atom at the empty
configuration. Its mean is $\mathbf1_Q\rho\,dx$. Thus in any finite
partition
\[
 \sum_Q m_Q=m,\qquad \sum_Q J_Q=J .
\]
The corresponding identities for $D$ and $V$ generally fail. For
either energy we lose the interaction of distinct cells. The sign of
the difference of these losses is the central issue.

For example, put exactly one point uniformly in the union of two
disjoint congruent cubes. In either cube the restricted law puts
probability $1/2$ on the empty configuration. Conditioning on presence
multiplies its intensity by two and its direct energy by four. Even
if this conditional energy were subsequently weighted by the
probability of presence, its contribution would be twice the correct
direct energy. The operation of restriction avoids this error.

All random partitions below are generated independently of the point
configuration. Decisions about which cells to refine may inspect the
original intensity. Conditional on the entire partition the identities
above still hold. At every finite stage we have finitely many
half-space tests in a bounded ball. Ties can be resolved by assigning
equality to one prescribed side of each test. Conditional on the
planes, all faces have zero intensity. Integrating their indicators
against the given density makes the stopping tests measurable.
We may use closed cells for diameter tests, discarding cells of zero
mass. A convex cell of positive volume has dense interior in its
closure, which justifies this convention.

\subsection{One partition}
At scale $t$ take a Poisson number of planes with mean $16R/t$. Choose normals $\theta$ uniformly on the unit sphere and offsets uniformly in $[-4R,4R]$, independently. The expected absolute projection of any segment of length $r$ is $r/2$, so its endpoints remain in the same cell with probability $\exp(-r/t)$. The kernel

\[
 W_t(x,y)=\frac{1-\exp(-|x-y|/t)}{|x-y|}
 =\int_0^{1/t}\exp(-u|x-y|)\,du
\]

is positive semidefinite on finite signed measures in the ball, with diagonal $1/t$. Indeed each integrand is an average of same-cell indicators at scale $1/u$, whose quadratic forms are sums of squared cell masses. Use the constant kernel at $u=0$.

For any current region, apply this positivity to the counting measure restricted to the region minus its mean, then take expectations. The pair cost with kernel $W_t$ plus the expected diagonal contribution $m/(2t)$ dominates the direct energy with kernel $W_t$, where $m$ is the mass of this region. Thus

\[
 G_{\rm region}\le \mathbb E_{\rm cut}\sum_{\rm children}G_{\rm child} +m/(2t).
\]

For any given partition the region laws are restrictions of the original law. We sample all planes independently of the particles. Assign points on a plane to a fixed side. The intensity has a density, so particle configurations charge any fixed plane with probability zero. For the kernel identity the boundary convention also works for arbitrary signed measures, since a plane through a given point has probability zero and the sum of squares of cell masses is bounded by the square of the total variation. No independence among particle positions is used.

\subsection{An exact identity for the localization loss}

The discarded term has an interpretation which will also explain
the difference between a count cutoff and a mass cutoff. For the
law on a current region $Q$ let
\[
 {\cal R}_Q(t)=\frac12\int_0^{1/t}
 \mathbb E_{\mathcal P_u}\sum_{B\in\mathcal P_u}
   \operatorname{Var}_{\mu}(\mu(B\cap Q))\,du ,
\]
where $\mathcal P_u$ is an auxiliary partition at scale $1/u$ and
$\mathcal P_0$ has a single cell. Variance is with respect to the
original particle law with the auxiliary partition held fixed.
Then
\begin{equation}\label{defect}
 G_Q=\mathbb E_{\rm cut}\sum_{Q'}G_{Q'}
                 +\frac{m_Q}{2t}-{\cal R}_Q(t).
\end{equation}
Indeed the quadratic form of $W_t$ on the centered restriction
is an integral of expected squares of centered cell counts. Expanding
it and taking the particle expectation gives exactly
\[
 2{\cal R}_Q(t)=2V_Q[W_t]+m_Q/t-2D_Q[W_t],
\]
where brackets indicate replacement of the Coulomb kernel by the
displayed kernel. The right side contains the full diagonal of the
counting measure, even though the distinct-pair energy omits it.
For example, a configuration with one point contributes $1/t$ to the
diagonal and zero to the distinct-pair term. Bounded count and
$W_t\le1/t$ justify all changes in the order of integration.
The pair of cut losses is $D_Q[W_t],V_Q[W_t]$, proving
\eqref{defect}.

At size $m_Q=k+\theta$, where $k$ is an integer and $0\le\theta<1$,
a count of that mean has variance at least $\theta(1-\theta)$.
This follows by averaging $(b-k)(b-k-1)\ge0$ for integer $b$.
One can apply this observation in each auxiliary cell. In particular
when the entire region has mass at most one, all its cell masses $v_B$
are at most one and
\[
 \sum_B v_B(1-v_B)\ \ge\ m_Q-m_Q^2.
\]
The expected localization error is then at most $m_Q^2/(2t)$.
For a fixed count in the original region the total variance at $u=0$
vanishes, whereas the variances after subdivision can be large.
In the universal bound below we only use nonnegativity of
$\mathcal R_Q(t)$, which holds regardless of these fluctuations.

\subsection{Stopping at a mass threshold}
At stage $j=0,1,\ldots$ take a fresh set of planes with $t_j=R2^{-j}$, cutting only regions of mass greater than $K$. To bound the total cost, let

\[
 M(x)=\sup_{r>0}\frac{1}{|B(x,r)|}\int_{B(x,r)}\rho,\qquad
 d=d(x)=(K/(5M(x)))^{1/3}.
\]

These are finite and positive for $\rho\,dx$-almost every $x$ when the mass is nonzero. A region containing $x$ with mass greater than $K$ must reach beyond distance $d$ from $x$, so $d\le R$ when such a region is cut.

For $0<d\le R$, the probability that the cell at $x$ after one cut at scale $t$ reaches distance $d$ is at most $6\exp(-d/(128t))$. For each signed coordinate axis ask for a normal within Euclidean distance $1/4$ of the axis and offset in $(\theta\cdot x,\theta\cdot x+d/4)$. The cap fraction is $1/64$ and the offset fraction is $d/(32R)$, giving mean $d/(128t)$ per axis. These six planes suffice since every unit direction has dot product at least $1/\sqrt3-1/4>1/4$ with one of the normals.

Let $P_j(x)$ be the probability that $x$ belongs to a region cut at stage $j$. For $j\ge1$ the preceding cut alone gives the preceding tail bound at $t_{j-1}$. Thus for $d\le R$,

\[
 \sum_j P_j(x)/t_j\le 1/R+12\sum_{i\ge0}t_i^{-1}\exp(-d/(128t_i))\le 3073/d .
\]

The $i$th summand in the exponential sum is bounded by twice the integral of $\exp(-du/128)$ on $[1/(2t_i),1/t_i]$. These intervals have disjoint interiors and the full integral is $128/d$. The first term is at most $1/d$. If $d>R$ the sum is zero.

\subsection{Summation over scales}
The centered maximal operator satisfies $\int M^{4/3}\le324J$. Its weak $L^1$ constant is at most $27$ by covering compact subsets of a level set by finitely many witnessing balls, then greedily choosing disjoint balls in decreasing radius and tripling them to cover. Discarding the part of $\rho$ at most $b/2$ gives

\[
 |\{M>b\}|\le (54/b)\int_{\rho>b/2}\rho .
\]

Integrating against $(4/3)b^{1/3}\,db$ gives the claimed bound since $216\cdot 2^{1/3}<324$. Hence $\int\rho M^{1/3}\le324^{1/4}J<5J$ for $J>0$. Summing the expected cutting costs gives at most

\[
 \frac{3073}{2}(5/K)^{1/3}\int\rho M^{1/3}\le 20000 K^{-1/3}J=eJ .
\]

After any finite number of stages apply the hypothesis to the stopped regions. Their $J$ values sum to at most $J$. The remaining gains are bounded above by the remaining direct energies. Their expected sum tends to zero by dominated convergence in the original direct integral, since the probability of still being in a heavy region tends to zero almost everywhere. This proves the assertion for bounded support. Restricting a fixed-particle law to increasing balls, allowing the count in each ball to vary, gives the general result by monotone convergence of $D,V,J$ separately.

\section{One large cube and one fine grid}\label{main3}

Consider a bounded-count law of bounded support with mean mass at most $K$. The empty law is trivial. Dilate all positions by the original $J$ so that $J$ becomes one, since $J,D,V$ all scale inversely with length. Use independent plane partitions from Section~\ref{main2}, now at a constant scale $t=K/e$. By translation enclose the support in a closed ball of diameter $R$ centered at zero. Cut only the regions of diameter greater than $L$, starting with the whole ball. For each point in a region being cut the probability of remaining in a region of diameter greater than $L$ is at most

\[
 q=6\exp(-L/(256t))=6\exp(-4)<1/2.
\]

Indeed such a cell reaches beyond distance $L/2$ from the point, so the six-cap estimate applies. After $j$ rounds the expected mass still needing cuts is at most $K q^j$. Summing the localization errors costs at most $K/(2t(1-q))\le e$. The expected direct energy of the unfinished regions after $j$ rounds is at most $q^j D$, by testing the first endpoint of each pair. Each stopped region $Q$ fits inside a cube of side $L$. Thus it suffices to prove

\[
 G_Q\le (A(e)+3e)J_Q \tag{4}
\]

for the restriction to each such region.

Write $m$ for its mean mass. We can assume $G_Q>0$ and $m\ge m_0$, since otherwise (2) gives the desired conclusion when $m<m_0$. In particular

\[
 1\ge J_Q\ge m^{4/3}/L\ge m_0^2/L,\qquad V_Q<D_Q\le3K^{2/3}J_Q .
\]

\subsection{Discretization} Translate the containing cube to the cube in Section~\ref{main1} and take the actual random counts $a_i$ in its small cubes. This law has finite support because the original count was bounded. It may still have counts larger than $T$. Compute the starred quantities using this law. Jensen and the pointwise cost bounds give $J_*\le J_Q$, $V_*\le V_Q$ and $D_*\le D_Q$. At distances $r\ge\eta$, the denominator of $c_{ij}$ is between $r$ and $r+4h$. Using the short-distance bound of Section~\ref{main1} for the rest,

\[
 D_Q-D_*\le 2\sqrt\eta\,J_Q^{3/2}+(4h/\eta)D_Q\le e J_Q .
\]

Here $2\sqrt\eta=e/4$ and $(4h/\eta)3K^{2/3}=(3e/4)K^{-1/3}$. The pair comparison only uses a pointwise lower bound on the true singular cost. Subtraction gives $G_Q\le F+eJ_Q$.

\section{Balancing the counts and making the law rational}\label{main4}

\begin{lemma} Any finitely supported count law of mean total at most $K$ can be replaced by a law on rows of total at most $3K$ with the same mean vector and no greater $V_*$. Here we use the unrounded costs.\end{lemma}
\begin{proof}

First suppose the probabilities are rational. Write the law as equally likely rows using a common denominator. Regard every particle as a separate labelled object attached to a fixed site, even when sites coincide. Redistribute the objects among the same number of rows to minimize the total within-row cost, without any count constraint. This finite minimization preserves all column totals.

Take two distinct rows with sizes $a,b$. For any subset of their pooled objects, swap the row of each object in this subset. Only pairs separated by the subset change their contribution. Optimality implies that the sum of costs of separated pairs originally in different rows is at least that for separated pairs originally within a row.

Integrate over the following cuts on the pooled objects.

\begin{enumerate}\item For each normal $\theta$ and offset $u$, use the subset with $\theta\cdot z_i>u$, with twice uniform probability measure on the unit sphere times Lebesgue measure in $u$. For a pair at distance $r$ the offset interval has length equal to the absolute projected distance, hence separation mass $r$. One may restrict offsets to the bounded projection range of the cube.
\item For each individual object add its singleton subset with weight $h$. Every pair of distinct objects gains separation mass $2h$, including a pair at a common site.\end{enumerate}

The combined separation mass cancels the denominator in $c_{ij}$ exactly. Summing over unordered pairs gives

\[
 ab\ge\binom a2+\binom b2,\qquad (b-a)^2\le a+b .
\]

Take $a$ to be a smallest row size, so $a\le K$. If $b>3K$ then $b-a>2K\ge2$ and $2(b-a)>a+b$, a contradiction. A single row already satisfies the bound. This proves the rational case.

For arbitrary probabilities, round down on a common mesh $1/q$ and add the missing probability to the empty row. The mean total stays at most $K$, and the means and costs converge to the original ones as $q\to\infty$. Apply the rational case to each law. All resulting laws lie in one compact probability simplex on the finite set of rows of total at most $3K$. A subsequential limit has the required mean vector and cost by continuity of those finite sums. \end{proof}

\subsection{Preserving the average}
Apply the lemma to the count law from Section~\ref{main3}. This preserves $J_*$ and $D_*$ and cannot decrease $F$. Its existence proof needs no effective subsequence selection, since the final search ranges over all tables with a prescribed finite number of rows.

\subsection{Rationalization} Whenever the mean vector decreases componentwise by total mass $u$, its discrete direct energy decreases by at most $Ku/h$, by expanding the difference of the two quadratic forms and using $c_{ij}\le 1/h$.

Each remaining count vector determines a point in dimension $s+1$ by adjoining its discrete pair cost. Preserve the average of these points by a mixture of at most $s+2$ of them. To see this, whenever more have positive weights, take an affine dependence and adjust weights along it until one vanishes, preserving nonnegativity, mass of the probability law and the average. This preserves both $D_*$ and $V_*$.

Round each weight down to a multiple of $1/H$, assigning the remainder to the empty vector. The mean decreases componentwise by total mass at most $(s+2)T/H$, so the cost in $F$ is at most

\[
 K(s+2)T/(hH)\le e m_0^2/(4L)\le eJ_Q/4.
\]

Assigning the missing probability to the empty vector can only decrease the expected discrete pair cost. The resulting table still has $J_*\le J_Q$ by monotonicity of the power function. Applying (3) gives (4), since the full loss including the fine grid and (3) is at most $(1+1/4+1)eJ_Q$. Summing (4) and adding the cost of the fixed-scale cuts gives $B=A(e)+4e$ in Section~\ref{main2}. This proves the upper bound in (1).

\section{Realizing a table without a singularity penalty}\label{main5}

Assume $A(e)>2e$ and pick a maximizing table. Then $F^->0$, $V_*\le D_*\le3KJ_*$ and $J_*\le2$. Sample a uniform row and place the indicated particles independently and uniformly in their respective small cubes. Then independently move each particle by a uniform vector on the sphere of radius $\eta$. Call this law $P'$. Its intensity is the convolution of the piecewise constant intensity with a probability measure, so $J'\le J_*$ by Jensen.

\subsection{Newton averaging}
For two points originally at distance $r>0$, the average inverse distance after one displacement is

\[
 \tfrac12\int_{-1}^1(r^2+\eta^2-2r\eta u)^{-1/2}\,du
 =1/\max(r,\eta).
\]

After two independent displacements the average is still at most $1/\max(r,\eta)$, since averaging the first expression over the other displacement preserves the cap $1/\eta$ and averaging the bound by the inverse distance gives $1/\max(r,\eta)$ again. Equality with $1/r$ holds for $r\ge 2\eta$. As $c_{ij}^{-1}\le r+4h$, even for two particles in the same small cube, we get

\[
 V'\le(1+4h/\eta)V_*\le V_*+(3e/4)J_* .
\]

The direct energy before displacement is at least $D_*$. By the same two-displacement formula applied to two independent draws from the mean intensity, its loss is bounded by the part below distance $2\eta$, hence by $2\sqrt{2\eta}\,J_*^{3/2}\le(e/2)J_*$. Consequently

\[
 G'\ge F^--(5e/4)J_*\ge(A(e)-5e/4)J_* .
\]

\section{Fixed count and optimality}\label{main6}

After sampling from $P'$ with realized count $b$, add $T-b$ independent uniform particles in a cube of side $U=32KT^2/(e j_0)$ at distance at least $U$ from the expanded cube. Permute all labels uniformly. The resulting law is symmetric with exactly $T$ particles. The new cube contributes at most $T^{4/3}/U\le T^2/U$ to $J$. Its internal pair cost is at most $3T^2/U$ by applying (2) to one uniform particle's density and counting pairs, and the cross pair cost is at most $T^2/U$. All additional direct terms are nonnegative.

Write $G_{\rm tot},J_{\rm tot}$ for the resulting functionals. Since $A(e)\le 3K$ and $J_*\ge j_0$, Section~\ref{main5} gives

\[
 G_{\rm tot}-(A(e)-2e)J_{\rm tot}
 \ge (3e/4)J_*-(4+3K)T^2/U\ge0.
\]

If $A(e)\le2e$ take $T$ independent uniform particles in a common unit cube. For their common one-point probability density $f$ the two terms are $T^2 D(f)$ and $T(T-1)D(f)$, so the gain $T D(f)$ is positive. This branch also gives a law of exactly the stated size.

\subsection{From a finite law to the optimal constant}
In particular the constructed laws with exactly $T$ particles give ratios within $7e$ of the optimal constant. As $e$ decreases we have $T=3\cdot20000^3 e^{-3}$. If $C_N$ denotes the best ratio at fixed particle number $N$, then $C_N$ is nondecreasing by adding any prescribed number of particles in a remote cube and taking its size and distance to infinity as above. Even for unbounded original support, the potential of a uniform unit mass in a cube of side $U$ is at most $(2\pi+1)/U$ everywhere by splitting at distance $U$, so the extra pair costs vanish. The added density tends to zero in $L^{4/3}$, giving convergence of $J$ by the triangle inequality. Choosing the largest $p$ with $T\le N$ gives

\[
 C-C_N=O(N^{-1/3}).
\]

Indeed, writing $a=3\cdot20000^3$, for $N\ge 8a$ we have $N<a\,2^{3(p+1)}$ and $C-C_N\le14(a/N)^{1/3}$. Equation (1) proves the series formula and its error bound. For any proposed rational $c<C$, increase $p$ until $b_p>\max(0,c)$, then use the construction at an index yielding that maximum. This terminates since $C>0$ by the one-particle example. For the converse, if every $A(e)-2e$ is at most $c$, then every admissible ratio is at most $c+7e$ at each precision, hence at most $c$. This identifies exactly the set of valid constants. The finite algorithm specifies the value and sharpness up to any prescribed error, although its enumeration is impractical.

\section{Arithmetic of the search and a sparse variant}\label{arith}

The error estimate by itself gives a modulus of convergence. For
reproducibility we give the integer predicates, a bound on the
length of a witness and a variant with a smaller set of candidate
tables. Throughout this section $e=2^{-p}$, $p\ge1$, and the
parameters are those of Section~\ref{main1}.

\subsection{Comparing the radicals}

Index a site by its three cell coordinates, starting at zero. For two
indices let $w$ be the sum of squared coordinate differences, so that
the distance of the centers is $\ell\sqrt w$. For a positive rational
$q$, the comparison
\[
             (\ell\sqrt w+2h)^{-1}\ge q
\]
is equivalent to the conjunction
\[
              1-2hq\ge0,\qquad
              (1-2hq)^2\ge \ell^2q^2w .
\]
The sign test matters even when $w=0$. For the density term,
write $u_i$ for the column sum. With $q\ge0$ the test is
\[
            \ell^{-1}(u_i/H)^{4/3}\le q
            \quad\Longleftrightarrow\quad
            u_i^4\le H^4\ell^3 q^3 .
\]
All denominators are positive. These predicates also decide equality,
so an exact multiple of a mesh needs no extra increment.

For example, let $w=2$, $\ell=1/2$ and $h=1$. The softened cost
is $1/(2+1/\sqrt2)$. Testing multiples of $1/16$ puts it in
$[5/16,6/16]$. At $q=5/16$ the squared comparison reduces to
$72\ge25$ after multiplication by $512$. At $q=6/16$ it becomes
$32\ge36$, which fails. The two ends have different uses, since
the direct term enters the gain positively while the pair term is
subtracted. In this example a comparison made only after squaring
would also accept $q=1$, an immediate error because the denominator
is at least two.

Let $\Delta_c=e j_0/(4T^2)$ and $\Delta_J=e j_0/(12Ks)$.
The cost mesh index is bounded above by
$\lceil1/(2h\Delta_c)\rceil$. Each density mesh index is at most
$\lceil T^2/(\ell\Delta_J)\rceil$ since $v_i\le T$ and $T\ge1$.
Bisection over these integer intervals suffices. The total direct
and pair terms after rounding are both multiples of
$\Delta_c/(2H^2)$, because each $v_i$ has denominator dividing $H$
and each second factorial moment has denominator dividing $H$.
The rounded density cost is a multiple of $\Delta_J$. All retained
nonempty tables give strictly positive denominator. Rational
comparisons of scores therefore use only cross multiplication.

\subsection{How many rows need distinct descriptions?}

A table with repetitions may be stored by listing the distinct
nonempty rows and their multiplicities. We can restrict this list
in advance, at a possible cost in the exact finite maximum.

\begin{proposition}\label{sparse}
Define $A_{\rm sp}(e)$ by the same rule, admitting at most $s+1$
distinct nonempty rows. Then
\[
 A_{\rm sp}(e)-2e\le C_T\le C\le A_{\rm sp}(e)+5e,
 \qquad 0\le A(e)-A_{\rm sp}(e)\le7e .
\]
\end{proposition}
\begin{proof}
After balancing in Section~\ref{main4}, fix the vector of means.
Each row $x$ has a vector $(1,x)$ in dimension $s+1$. If the
positive weights use more than $s+1$ rows, find a nonzero dependence
among these vectors. Its coordinates sum to zero, so both signs occur.
Of the two possible directions along this dependence, choose one for
which the expected unrounded pair cost does not increase. This is
possible by linearity. Move until the first weight vanishes. All the
means and the total weight stay fixed. Iterate on the smaller support.

The resulting law has at most $s+1$ rows. Rounding down the weights
and sending the surplus to the empty row produces at most $s+1$
nonempty rows. The mass loss estimate, which used $s+2$, remains
valid. Thus the proof of the upper bound works inside the restricted
search. The lower construction applies to every maximizing table in
that search. Finally $A_{\rm sp}\le A$ by inclusion, and the original
lower bound $A-2e\le C$ gives the stated difference.
\end{proof}

\subsection{A bound in bits}

The following estimate is an upper bound for the sparse rule with
no numerical oracle. Put $z=2^p$. Up to positive constant factors the
sizes are
\[
\begin{array}{c|cccccccc}
 & K&T&L&h&n&s&H&j_0\\ \hline
 \text{order}&z^3&z^3&z^4&z^{-6}&z^{10}&z^{30}&z^{53}&z^{-110}.
\end{array}
\]
For instance the exponent in $H$ is
$30+3+3+4+6+1+6=53$.
All integer parameters and rational mesh endpoints have $O(p+1)$
bits. Here and below rational numbers are pairs of integers. In
particular the bisections just described take $O(p+1)$ steps
apiece. Common meshes keep the intermediate sums polynomial in
bit length even when they contain exponentially many summands.

List a row by at most $T$ site indices, sorted with repetitions,
followed by its multiplicity written in binary. A reserved symbol
can mark unused slots. Each of the $s+1$ records uses
$O((T+1)(p+1))$ bits, so the witness length is
\[
                    O\big((p+1)2^{33p}\big).
\]
Check the multiplicities and the mean mass before computing any
ratios. A leftover weight is the empty row. For each configuration
one can form all its pair contributions in time polynomial in $T$,
$s$ and $p$. For the direct term compute the column totals first.
The mesh indices are determined by the two predicates above, and
the final comparison has positive denominator. This is a deterministic
verification in time polynomial in $z$ for a given record list and
a threshold of $O(p+1)$ bits.

Enumerating all strings up to the stated length and retaining a
maximizer therefore computes $A_{\rm sp}(2^{-p})$ in at most
\[
                 2^{O((p+1)2^{33p})}
\]
bit operations. This bound concerns the full exhaustive search.
It gives no lower bound on the complexity of approximating $C$.
The precision can be chosen first. For example $p=k+3$ makes the
width of the two-sided interval less than $2^{-k}$ for every
integer $k\ge0$.

\subsection{What the finite record certifies}

Given a rational $c<C$, a record passing the cutoff with score
strictly greater than $c+2e$ certifies failure of the universal
inequality at $c$ whenever the score is greater than $2e$.
Indeed the recovery argument only uses the score of the chosen
table and its upper bound $3K$. The proof never needs maximality
in that direction. Such a record eventually exists by
Proposition~\ref{sparse} and $C>0$. In the other direction a
single high-scoring record gives no universal upper bound. One
must control the entire search, or supply an independent argument
bounding its maximum. The equality case $c=C$ need not be
recognizable by waiting for a strict comparison.

One can combine evidence from different precisions. For each $p$
intersect the first $p$ closed intervals from the sparse rule with
$[0,\infty)$. These rational intervals are nested and nonempty,
and their lengths are at most $7\cdot2^{-p}$. Their lower ends
are accompanied by an index and a table whenever positive.
Taking successive differences gives a second nonnegative series
for the identical real number. The terms differ because a
restriction on support can change which rational tables win at
individual precisions.

\section{The sharp count bound for reciprocal cut costs}
\label{Xsec:counts}

The row cap in the finite rule allows substantial slack. We determine
exactly how far the two-row argument can go if one retains only the
cut representation of the distance. There are two issues. First, the
regularization in the denominator rules out equality in certain
integer cases. Second, a split of two rows that minimizes cost on
their pooled objects need not a priori occur in any minimizing law
at prescribed means. We will realize every admissible pair of distinct
sizes by such a law.

\subsection{The finite model}

Write $I=\{1,\ldots,s\}$ for the sites. For $U\subset I$ put
$\delta_U(i,j)=|\mathbf{1}_U(i)-\mathbf{1}_U(j)|$. A cut
semimetric on $I$ has the form
\begin{equation}\label{Xeq:cut}
 d_{ij}=\sum_U \lambda_U\delta_U(i,j),\qquad
 \lambda_U\ge0,\qquad W=\sum_U\lambda_U .
\end{equation}
We take only nonempty proper cuts, and allow different sites at zero
distance. The map $i\mapsto(\lambda_U\mathbf{1}_U(i))_U$ realizes
$d$ in $\ell^1$. Conversely, cutting each real coordinate at each
successive value gives such a representation for any finite subset
of $\ell^1$ in finite dimension. For the general geometry of this
cone see Deza and Laurent \cite{XDL}.

The Euclidean distances of the grid are included. Indeed for each
unit normal $\theta$ group the offsets $t$ by the subset of sites
satisfying $\theta\cdot z_i>t$. Average the lengths of their offset
sets over the uniform probability on the sphere in three dimensions
and multiply by two. A pair contributes twice the mean absolute
projection of its difference vector, hence its distance. The total
weight $W$ is twice the mean projected width, at most twice the
diameter. The stability bounds below can use this estimate without
listing any cuts.

Fix $h>0$, and define the cost of a row $x\in\mathbb{Z}_{\ge0}^s$ by
\[
 c_{ij}=(d_{ij}+2h)^{-1},\qquad
 E(x)=\sum_i c_{ii}\binom{x_i}{2}
       +\sum_{i<j}c_{ij}x_i x_j .
\]
Write $c_{\min}=\min_{i,j}c_{ij}>0$. Throughout this section a law
has a prescribed mean vector $v$, with $m=\sum_i v_i$. We minimize
$V_*=\mathbb{E}E(x)$ over all such laws, allowing arbitrary row
sizes $|x|=\sum_i x_i$. Call the infimum $V_{\min}(v)$. Both $D_*$
and $J_*$ remain fixed during this minimization.

There is a minimizer. Independently rounding each coordinate of $v$
up or down with the correct mean gives a finite competitor. The bound
$E(x)\ge c_{\min}\binom{|x|}{2}$ gives a uniform second moment
along a minimizing sequence. The laws are tight on the countable
row space, since bounded-size rows form a finite set. A diagonal
subsequence converges pointwise to a probability law. Uniform
integrability of $|x|$ preserves each prescribed mean, and Fatou's
lemma gives minimality.

\subsection{The loss in a two-row exchange}

Take two rows $x,y$ of sizes $a\le b$. Label their $a+b$ objects,
including all copies at any one site. A subset $S$ of the labels
flips the row membership of its members. Denote the resulting rows
by $x_S,y_S$ and put
\[
 \Delta(S)= E(x_S)+E(y_S)-E(x)-E(y),\qquad
 \Gamma(x,y)=\max_S\{-\Delta(S)\}.
\]
The empty choice makes $\Gamma\ge0$. This optimization is a
weighted maximum cut on the pooled labels, since each pair is paid
for precisely when it lies on the same side. We use the exact
finite objective, with no approximation algorithm required
\cite{XGW}.

\begin{lemma}\label{Xlem:slack}
For $b>0$ the improvement satisfies
\begin{equation}\label{Xeq:slack}
 \Gamma(x,y)\ \ge\
 \frac{\big[(b-a)^2-a-b+4ha c_{\min}\big]_+}
      {2(W+hb)},\qquad [u]_+=\max(u,0).
\end{equation}
In particular, if $\Gamma=0$ and $a>0$, then $(b-a)^2<a+b$.
If $\Gamma=0$ and $a=0$, then $b\le1$.
\end{lemma}

\begin{proof}
Let $S_U$ consist of the labels at sites in $U$, and write
$\Delta_i$ for the change at a singleton label $i$. In expressions
involving labels we evaluate $c_{ij}$ at their sites. Only pairs
separated by a flip set change cost. A formerly cross-row pair
contributes its cost and a formerly internal pair contributes its
negative. Summing gives the exact identity
\begin{equation}\label{Xeq:singleton}
 \sum_U\lambda_U\Delta(S_U)+h\sum_i\Delta_i
  =ab-\binom a2-\binom b2=\frac{a+b-(b-a)^2}{2}.
\end{equation}
Indeed the coefficient multiplying each signed pair cost is its
distance plus $2h$, including at a common site. This is the
finite cut version of the Coulomb exchange in
\cite[Theorem~3.15]{DLN}, with singleton flips supplying the
regularization.

For two labels originally in different rows,
\[
 \Delta_i+\Delta_j=\Delta(\{i,j\})+2c_{ij}.
\]
The pair itself is counted twice in the individual changes and
never changes when the two labels move together. Match the $a$
labels of the smaller row injectively to the other row. Summing
over the matched pairs and the $b-a$ remaining singletons gives
$\sum_i\Delta_i\ge 2a c_{\min}-b\Gamma$.
Each site cut contributes at least $-\Gamma$ before weighting.
Putting both bounds into \eqref{Xeq:singleton} proves the result.
\end{proof}

The matching step distinguishes the soft cost from the singular
Coulomb calculation. In particular, discarding the singleton sum
after using just its sign would permit the pair of sizes $1,3$.
The lemma excludes this pair even when several objects share a site.

\subsection{An integer envelope and its use in the table rule}

For an integer $a\ge0$ define
\[
 d_0(0)=1,\qquad
 d_0(a)=\left\lceil\frac{1+\sqrt{1+8a}}{2}\right\rceil-1
 \quad(a\ge1).
\]
For $a\ge1$ this is the largest integer $j$ with
$j(j-1)<2a$. The map $a\mapsto a+d_0(a)$ is increasing. For real
$m>0$ set
\begin{equation}\label{Xeq:cap}
 a_m=\lceil m\rceil-1,\qquad B(m)=a_m+d_0(a_m),
 \qquad B(0)=0.
\end{equation}

\begin{theorem}\label{Xthm:envelope}
Every minimizer at mean vector $v$ is supported on rows of size
at most $B(m)$. If $m\ge1$ and $a<b$ are two sizes in its support
with $a>0$, then $b\le a+d_0(a)$. For each $m>0$ there exists a
finite cut metric and a mean vector of total $m$ for which the
unique minimizer attains the cap with positive probability.
\end{theorem}

\begin{proof}[Proof of the upper bound]
If two distinct rows have positive probabilities, remove the same
small mass from each and put that mass on each of their flipped
rows. The mean vector is unchanged because the sum of the two
rows is unchanged. Hence $\Gamma=0$ for each such pair. Apply
Lemma~\ref{Xlem:slack}. In a nonconstant size distribution some
size $a<m$ occurs. Every size above it is at most $a+d_0(a)$,
which is bounded by $B(m)$ since $a\le a_m$. Constant size also
satisfies the bound because $d_0(a_m)\ge1$. The zero-mean law
is concentrated on the empty row. Sharpness will follow from
Theorem~\ref{Xthm:realize}.
\end{proof}

For $m=2$ the size is forced to equal two, since $B(2)=2$.
For $2<m\le3$ the cap becomes four. In general
$B(m)=m+\sqrt{2m}+O(1)$ as $m\to\infty$. Thus one may form a
variant of the finite rule with $T=B(K)$ and recompute every
quantity depending on $T$, including $H$. The minimization above
preserves the means and decreases the pair cost. The resulting
rows admit the same reduction by affine dependence and rounding
to a probability mesh. At the dyadic precisions under consideration
$K\le B(K)\le3K$, so the subsequent estimates with this new cap
still apply. This gives a different sequence of finite searches
with the same error guarantee and the same exponent in the
particle estimate.

\subsection{Stability at fixed mean vector}

The preceding support conclusion has a quantitative version even
when no pointwise exchange inequality is assumed. Put
$\varepsilon=V_*-V_{\min}(v)$ for a law of finite cost.
For $m>0$ abbreviate $A=a_m$, $B=B(m)$ and define
\begin{equation}\label{Xeq:gap}
 \gamma_m=
 \frac{(B+1-A)^2-A-(B+1)+4hA c_{\min}}
      {2(W+h(B+1))}.
\end{equation}
Here $A$ denotes an integer in the support argument, independent of
the rational search value $A(e)$. The numerator is strictly
positive. For $A=0$ its value is two, and for $A>0$ the first
three terms together are nonnegative by maximality of $d_0(A)$.

\begin{proposition}\label{Xprop:stability}
For $m>0$ the probability above the exact cap satisfies
\begin{equation}\label{Xeq:tail}
 \mathbb{P}\{|x|>B\}
 \le \frac{\varepsilon}{\gamma_m}
       \max\left\{1,\frac{A+1}{B-A}\right\}.
\end{equation}
More generally, for independent rows $x,y$ from the same law,
\[
 \mathbb{E}\Gamma(x,y)\le2\varepsilon .
\]
\end{proposition}

\begin{proof}
For the last inequality choose a minimizing split of each pooled
pair, breaking ties by a fixed order, and keep either output with
probability one half. The resulting law has mean $v$ and its cost
falls by $\mathbb{E}\Gamma/2$.

For the first assertion every pair of sizes $a\le A$ and
$b\ge B+1$ admits an improvement of at least $\gamma_m$.
To see this put $\kappa=4h c_{\min}\le2$ and
$Q(a,b)=(b-a)^2-a-b+\kappa a$. For $b-a\ge1$ this expression
decreases as $a$ increases, by differentiation. Moreover
\[
 b\,\partial_b Q-Q=b^2-a^2+(1-\kappa)a>0
 \qquad(b\ge a+1).
\]
As $\partial_b Q>0$ here, $Q/(W+hb)$ increases with $b$.
Lemma~\ref{Xlem:slack} now gives the claimed uniform improvement.

Let $\alpha=\mathbb{P}\{|x|\le A\}$ and
$\beta=\mathbb{P}\{|x|>B\}$. Match mass $\min(\alpha,\beta)$
of the low rows with equal mass of the high rows, using the product
of their two conditional laws if both masses are positive. Replace
each matched pair by an optimal split and leave the rest of the
law unchanged. This preserves the vector mean and saves at least
$\gamma_m\min(\alpha,\beta)$ in expected cost. Finally
\[
 m\ge(A+1)(1-\alpha)+(B-A)\beta,\qquad m\le A+1.
\]
Consequently $\alpha\ge (B-A)\beta/(A+1)$, proving
\eqref{Xeq:tail}. Matching the two tails explicitly avoids a loss
when both are rare.
\end{proof}

The dependence on the cost scale is necessary. With one site, mean
one and $0<t<1/2$, put probabilities $t,1-2t,t$ on counts $0,1,2$.
Then $V_{\min}=0$, $\varepsilon=t/(2h)$ and
$\gamma_1=1/(2h)$ using $W=0$. Equality holds in
\eqref{Xeq:tail}. No uniform estimate of smaller order in
$\varepsilon$ holds even at this one mean vector.

The statement concerns optimality at the specified means. Rounding
a law generally changes its means. For a finite calculation at
fixed means and common cap $R$ on the competing rows, replacing
each cost by a number within $\delta$ changes any expected row cost
by at most $\delta\binom R2$. Thus a minimizer of the rounded
problem is within $2\delta\binom R2$ of the true optimum provided
the feasible class contains a true optimizer and all its rows
satisfy the cap. An additional restriction on denominators of the
probabilities requires a separate feasibility or approximation
argument.

\section{Realizing the extremal sizes}
\label{Xsec:sharp}

\subsection{Designing the distances}

We first construct the distance matrix on a labelled set. For
integers $1\le a<b$ split $a+b$ sites into classes $P,Q$ of sizes
$a,b$. Call an unordered pair internal if both ends belong to the
same class, and crossing otherwise. Put
\[
 r=\binom a2+\binom b2,\qquad t=ab .
\]
Thus $r<t$ exactly when $(b-a)^2<a+b$. We want $P,Q$ to
maximize the sum of reciprocal distances of crossing pairs.
Taking all distances equal would favor a balanced partition.
Instead we choose distances using the first variation of a
logarithmic objective. This use of a directional derivative on a
design simplex is related to the extremum principle of Kiefer and
Wolfowitz \cite{XKW}. We give the finite argument in full.

\begin{lemma}\label{Xlem:design}
There is a cut metric $d$ with positive distances on all distinct
sites such that every nonempty proper $U\subset P\cup Q$ satisfies
\begin{equation}\label{Xeq:design}
 \sum_{\rm crossing}\frac{\delta_U(i,j)}{d_{ij}}
  -\sum_{\rm internal}\frac{\delta_U(i,j)}{d_{ij}}
 \ \ge\ (t-r)\sum_{\rm crossing}\delta_U(i,j).
\end{equation}
\end{lemma}

\begin{proof}
Write $C_U=\sum_{\rm crossing}\delta_U(i,j)$. This is positive
because the complete bipartite graph on $P,Q$ is connected.
In the compact convex hull of the finitely many vectors
$\delta_U/C_U$, maximize
\[
             \Phi(d)=\sum_{\rm internal}\log d_{ij}.
\]
The normalized singleton cuts averaged with positive weights give
a feasible vector strictly positive on distinct sites. At any
sequence approaching a zero internal distance the objective tends
to $-\infty$, since all coordinates are bounded. Therefore the
maximum is attained with positive internal distances. Average a
maximizer over permutations within each class. Feasibility and
concavity preserve maximality, and the crossing distances now all
equal $1/t$, since their sum is one throughout the convex hull.

Differentiate along the segment from this maximizer to
$\delta_U/C_U$ at its initial point. The derivative is nonpositive,
so
\[
 \frac{1}{C_U}\sum_{\rm internal}\frac{\delta_U(i,j)}{d_{ij}}
 \le \sum_{\rm internal}\frac{d_{ij}}{d_{ij}}=r .
\]
The crossing sum in \eqref{Xeq:design} is $t C_U$.
The maximizing vector is a cut metric by its construction and
the strict positivity just proved.
\end{proof}

In the limiting case $r=t$ the argument supplies an unshifted
two-row optimum on distinct labels. For example, the sizes
$a=j(j-1)/2$, $b=j(j+1)/2$ give equality for every integer
$j\ge2$. Lemma~\ref{Xlem:slack} shows that any positive offset
destroys this equality case for a minimizing split. The strict
case is more robust.

\subsection{From two complementary rows to a global optimum}

\begin{theorem}\label{Xthm:realize}
Fix $h>0$ and $1\le a<b$ with $(b-a)^2<a+b$. There is a finite
cut metric on $a+b$ sites such that, for every $0<\theta<1$,
the law
\[
     (1-\theta)\,\delta_{\mathbf{1}_P}
                  +\theta\,\delta_{\mathbf{1}_Q}
\]
is the unique minimizer at its mean vector. Here $\delta_x$
denotes unit mass at the row $x$. The cut weights may be taken
rational.
\end{theorem}

\begin{proof}
Use the metric in Lemma~\ref{Xlem:design}, replacing $d$ by $Ld$
for a large scalar $L$. For distinct sites,
$L/(Ld_{ij}+2h)\to1/d_{ij}$. Every nontrivial flip of the
partition $P,Q$ strictly increases its internal cost for all
sufficiently large $L$, because there are only finitely many
choices and $t-r>0$. Thus among subsets of the labelled sites
the cut weight for $c_{ij}=(Ld_{ij}+2h)^{-1}$ has precisely the
two maximizers $P,Q$. Also take $L$ large enough that
\[
            p_i=\frac12\sum_{j\ne i}c_{ij}< c_{ii}
                     \quad\text{for every }i .
\]
The right side stays at $1/(2h)$ while the left sides tend to zero.

For an arbitrary subset $S$ the exact identity
\[
 E(\mathbf{1}_S)-p\cdot\mathbf{1}_S
      =-\frac12\sum_{i\in S,\ j\notin S}c_{ij}
\]
follows by counting internal pairs twice in the unhalved price
sum. For any row with $x_i\ge2$, deleting one copy at $i$
decreases $E(x)-p\cdot x$ by
\[
 c_{ii}(x_i-1)+\sum_{j\ne i}c_{ij}x_j-p_i>0 .
\]
Hence the only minimizers of this affine modification on all
integer rows are $\mathbf{1}_P,\mathbf{1}_Q$. Its expectation
differs from $V_*$ by a fixed amount at the given means. Equality
forces support on those two rows, and the means prescribe their
probabilities. Finally all cut comparisons and price inequalities
used after scaling are strict. Approximating the finitely many
positive cut weights by positive rationals preserves them.
\end{proof}

To finish Theorem~\ref{Xthm:envelope}, if $m>1$ choose
$a=a_m$ and $b=B(m)$. For $m>2$ one has $d_0(a)\ge2$,
so $a<m<b$. For $1<m<2$ the same strict inequalities hold with
$a=1$ and $b=2$. In both cases use the last theorem with
$\theta=(m-a)/(b-a)$. At $m=2$ the one-site law of constant
size two is forced by the cap. If $0<m\le1$,
the unique one-site optimizer puts mass $m$ on size one and the
rest on zero. This proves sharpness for every positive mean.

There is also a sharp fluctuation statement. For fixed $m>1$,
the largest possible variance of the row size among minimizing
laws in this class is
\begin{equation}\label{Xeq:variance}
 \max_{\substack{1\le a<m<b\le B(m)\\
                  a,b\ \mathrm{integers},\ (b-a)^2<a+b}}
                    (m-a)(b-m).
\end{equation}
Indeed, in any nonconstant optimizer take its smallest and largest
sizes $a,b$. The smaller is positive by Lemma~\ref{Xlem:slack}
and the mean assumption. Taking expectations in
$(|x|-a)(b-|x|)\ge0$ bounds the variance by the displayed product.
Theorem~\ref{Xthm:realize} realizes equality for every pair listed.
If the index set is empty the maximum is interpreted as zero.
For $0\le m\le1$ the variance equals $m(1-m)$ by the cap.

\subsection{Finite certificates for the extremal metrics}

There is a smaller search for examples than enumerating the full
cut cone. In the case $2\le a<b$ let $u,v,w$ be the distances
within $P$, within $Q$ and between the classes, respectively, of a
metric invariant under both permutation groups. For
$0\le i\le a$, $0\le j\le b$, omit the two constant cuts
$(0,0),(a,b)$. Choosing uniformly among cuts with these two
intersection sizes gives the vector
\[
 D_{ij}=\left(
  \frac{2i(a-i)}{a(a-1)},  \frac{2j(b-j)}{b(b-1)},  \frac{i(b-j)+j(a-i)}{ab}\right).
\]
Every invariant cut metric is a nonnegative combination of these
vectors, by averaging its decomposition over the two groups.
In fact three vectors suffice. If more than three have positive
coefficients, a linear dependence among them allows one to vary
the coefficients without changing the sum. Take the sign of the
dependence so some coefficient decreases, and stop at the first
zero. Repetition gives the stated bound. For $a=1$ omit the first
coordinate and use two vectors.

For a positive combination on a chosen set of at most three
generators, define $p=(w+2h)/(u+2h)$ and
$q=(w+2h)/(v+2h)$. The complete strict cut test is the list
\begin{equation}\label{Xeq:orbits}
    i(b-j)+j(a-i)>p i(a-i)+q j(b-j)
\end{equation}
for the same nonconstant indices. Indeed each side measures the
change for that flip, in units of the crossing cost. The price
test for repeated sites adds only two inequalities,
\[
 \frac{a-1}{u+2h}+\frac{b}{w+2h}<\frac1h,\qquad
 \frac{b-1}{v+2h}+\frac{a}{w+2h}<\frac1h .
\]
When $a=1$ all terms using $u$ are simply omitted.
The symmetric maximizer in Lemma~\ref{Xlem:design} after scaling
is strictly feasible for these tests when $t>r$. After the
three-generator reduction, sufficiently close rational
coefficients are still feasible. Consequently for rational $h$
one may enumerate the triples of generators and rational weights
by increasing height, testing with integer arithmetic after clearing
denominators. The existence proof guarantees termination. It
requires no numerical evaluation of a logarithm.

These certificates check the entire optimization over laws with
the stated means. For instance let $g$ be the smallest left side
minus right side in \eqref{Xeq:orbits}, and let
$\sigma=\min_i(c_{ii}-p_i)>0$ for the half-sum prices of
Theorem~\ref{Xthm:realize}. Any binary row outside the two
prescribed rows pays at least $g/(2(w+2h))$ above the affine
minimum, by the cut identity for prices. A row containing a
repetition pays at least $\sigma$ above it, by deleting one
copy. Thus at the prescribed means a law of cost excess
$\varepsilon$ places mass at most
\[
  \frac{\varepsilon}{\min\{\sigma,\,g/(2(w+2h))\}}
\]
outside those two rows. Here the conclusion controls the entire
occupation vector. Bound \eqref{Xeq:tail} applies to the broader
class of arbitrary finite cut metrics and controls only its size.

\subsection{A six-site optimizer and its geometric limitation}

Take $a=2$, $b=4$ and form a random cut. With probability one half
choose one site of $P$ and two sites of $Q$, uniformly and
independently between classes. With the remaining probability take
a uniform singleton of $Q$. Use separation probabilities as the
distances. The within-$P$, within-$Q$ and crossing distances are
respectively
\[
   d_P=\frac12,\qquad d_Q=\frac{7}{12},\qquad
   d_{PQ}=\frac38 .
\]
Indeed a specified pair of $Q$ has separation probabilities $2/3$
and $1/2$ under the two choices. A crossing pair has probabilities
$1/2$ and $1/4$.

For $h=1/100$ normalize the costs by the common crossing cost.
The two internal costs become $p=79/104$ and $q=237/362$.
Flipping $i$ sites of $P$ and $j$ of $Q$ increases the normalized
internal cost by
\[
       4i+2j-2ij-pi(2-i)-qj(4-j).
\]
For $i=0$ and $j\ge1$ this is positive since $3q<2$.
For $i=1$ it is at least $4-p-4q>0$. Complementation handles
$i=2$ apart from the full flip. The unnormalized cost of a
repeated site is $50$, whereas every off-diagonal cost is below
three. Thus each half-sum price in Theorem~\ref{Xthm:realize}
is below $15/2$. At means $v_i=1/2$ the unique optimizer mixes
the sizes two and four equally, even though its total mean is
the integer three.

This example cannot be installed as six Euclidean grid sites in
any dimension. Assign coefficients $1/2$ to the two sites of $P$
and $-1/4$ to the four sites of $Q$. For any Euclidean distances
and any real coefficients $u_i$ summing to zero, expansion gives
\[
 \sum_{i,j}u_i u_j |z_i-z_j|^2
       =-2\left|\sum_i u_i z_i\right|^2\le0 .
\]
Here the left side for the proposed distances would be
$d_P^2/2+3d_Q^2/4-2d_{PQ}^2=19/192>0$.
Consequently sharpness in the cut cone alone leaves open the
possible improvement from three-dimensional geometry. It also
gives no lower bound on the convergence rate of $C_N$.

\subsection{Exact checks with coincident labels}

Consider the three collinear sites $0,1,2$ at $h=1$. For
$x=(x_0,x_1,x_2)$ the integer cost is
\[
 12 E(x)=6\sum_i\binom{x_i}{2}
       +4(x_0x_1+x_1x_2)+3x_0x_2.
\]
At pooled totals $(2,2,2)$ there are $27$ ordered splits into two
count rows. The minimum scaled total cost is $22$, attained only
by two copies of $(1,1,1)$. At this split each of the two cuts
between consecutive sites leaves the count rows unchanged.
Flipping a single label raises the scaled cost by six. Hence the
left side of \eqref{Xeq:singleton}, multiplied by twelve, is
$6\cdot6=36$, in agreement with $12(9-3-3)$. Omitting the
singleton correction here would give zero.

For completeness the following gives an integer reproduction rule
for the larger check. For each triple $w$ of nonnegative totals with
$|w|\le12$, list $0\le x_i\le w_i$ and store
$f(x)=12(E(x)+E(w-x))$. At every minimizing $x$ put
$a=|x|$ and $b=|w|-a$. Let $x^{(t)}$ replace $x_i$ by $w_i-x_i$
for all $i\ge t$. Form the two integers
\[
 \begin{aligned}
 U&=\sum_{t=1,2}\big(f(x^{(t)})-f(x)\big),\\
 Z&=\sum_i (w_i-x_i)\big(f(x+e_i)-f(x)\big)\\
   &\hspace{1.3em}+\sum_i x_i\big(f(x-e_i)-f(x)\big),
 \end{aligned}
\]
where $e_i$ is the coordinate unit vector and zero multiplicities
are skipped before evaluation. Test $U+Z=6(a+b-(a-b)^2)$ and
$(a-b)^2\le a+b$. These tests pass on all $455=\binom{15}{3}$
triples and their $826$ minimizing ordered count splits. Multiplicity
in $Z$ counts labels, even though the minimizing splits here are
counted only as pairs of vectors.

A separate calculation uses three ordered rows of size two each.
There are six row types and $216$ ordered tables giving $28$
different column totals. For totals $(2,2,2)$ the histogram is
\[
\begin{array}{c|rrrr}
 36V_* &11&12&14&18\\ \hline
 \text{number of tables}&6&3&6&6
\end{array}
\]
Since the rows are equiprobable, $36V_*$ is the sum of their
three scaled costs. With no repeated-site row the only way to
have the required totals is to use each distinct pair once,
giving cost $4+4+3=11$. With one repeated-site row the other
two are the same pair on the remaining sites, giving $12$ or
$14$. Two repeated-site rows force all three to be repeated,
giving $18$. These finite checks distinguish the unordered-pair
factor in $V_*$ from the probability weight of a row.

\section{Adaptive localization for Riesz interactions}\label{Zsection}

The cutting method admits a second form in which one can calculate the
localization error without a covering lemma. This gives a smaller
coefficient in the particle estimate and applies in every dimension to a
range of Riesz interactions. We index independent refinements by a
parameter measuring the diagonal contribution to the error. At each
value of this parameter a truncation of the density bounds the total
expected mass still requiring refinement.

For this section let
\[
 d\geq 1,\qquad 0<s\leq 1,\qquad s<d,\qquad
 \alpha=s/d,\qquad p=1+\alpha .
\]
The letter $s$ now denotes the interaction exponent. Write $\omega_d$
for the volume of the Euclidean unit ball. For a law of a finite point
configuration $\Xi$ in $\mathbb R^d$ with expected counting measure
$\rho(x)\,dx$, use
\begin{align*}
 m&=\int\rho,\qquad J=\int\rho^p,\qquad
 D=\frac12\iint\frac{\rho(x)\rho(y)}{|x-y|^s}\,dx\,dy,\\
 V&=\mathbb E\sum_{i<j}|x_i-x_j|^{-s},\qquad G=D-V .
\end{align*}
We assume $m,J,V$ finite. The direct term is finite by the estimate
below. The empty law is allowed in inequalities, and all ratios require
$m>0$. In the grand-canonical problem the count can vary and can be
unbounded. Define
\begin{align*}
 C^{\rm gc}&=\sup G/J,\qquad
 C^{\rm gc}(K)=\sup_{m\leq K}G/J,\\
 C_N&=\sup_{\#\Xi=N\ {\rm a.s.}}G/J,\qquad C=\sup_{N\geq1} C_N .
\end{align*}
Uniform random labelling identifies the third supremum with the one over
symmetric probability laws. The dimension and exponent are implicit in
all four constants.

\begin{theorem}[Mass and particle bounds]\label{Zmain}
Set
\[
 B_{d,s}=\omega_d\Gamma(1+d/s),\qquad
 L_{d,s}=\frac{B_{d,s}^{\,\alpha}}{1-\alpha^2},
 \qquad
 K_N=\left\lceil\frac{2N+3-\sqrt{8N+9}}2\right\rceil .
\]
The constants satisfy $C^{\rm gc}=C<\infty$. For every $K>0$ and
integer $N\geq1$,
\begin{align}
 0\leq C^{\rm gc}-C^{\rm gc}(K)&\leq L_{d,s}K^{-\alpha},
       \label{Zgc}\\
 C^{\rm gc}(K_N)&\leq C_N\leq C^{\rm gc}(N),\label{Zsand}\\
 0\leq C-C_N&\leq L_{d,s}K_N^{-\alpha}.\label{Zrate}
\end{align}
In particular $\limsup_{N\to\infty}N^\alpha(C-C_N)\leq L_{d,s}$.
\end{theorem}

The mass estimate transfers a bound valid for all intensities of
bounded total mass to arbitrary intensities. The passage to fixed
count uses the support principle of Di Marino, Lewin and Nenna
\cite[Theorems 3.9 and 3.15]{DLN}. We give a two-copy proof adapted
to fractional powers and track the rounding of the count threshold.

For context, the localizations in \cite{GS,UEG} address the cost of
decomposing large systems. Hainzl and Seiringer \cite{ZHS} give radial
kernel decompositions, and Cotar and Petrache \cite{ZCP} use a
decomposition for Riesz interactions in asymptotic transport problems.
In a prescribed-density limit one often scales a single profile to
large mass. Here the profiles in a maximizing sequence for $C_N$ may
change with $N$. This is why a bound proportional to the actual $J$
of each input law is useful. The fixed-count questions of compact
support and attainment are studied in \cite{ZDL,ZRos}. We need neither
an optimizer for $C_N$ nor a structural hypothesis on one.

\subsection{An elementary bound at fixed mass}

For later use put $q=(d+s)/(2s)$, so $q>1$, $sq<d$ and
$2/p+1/q=2$. Young's inequality followed by H\"older's inequality
gives, for any $a>0$,
\[
 D\leq\frac12\left(\frac{d\omega_d}{d-sq}\right)^{1/q}
              a^{d/q-s}J^{2/p}+\frac{m^2}{2a^s}.
\]
In the first term we took the $L^q$ norm of
$|x|^{-s}{\bf1}_{|x|<a}$, and in the second we used the total
mass twice. Taking $a^s=m^p/J$ for $m>0$ yields
\begin{equation}\label{Zdirect}
 D\leq H_{d,s}m^{1-\alpha}J,\qquad
 H_{d,s}=\frac12\left[1+
 \left(\frac{d\omega_d}{d-sq}\right)^{1/q}\right].
\end{equation}
This proves finiteness of $C^{\rm gc}(K)$. Positivity follows by
placing a single particle uniformly in the unit cube with probability
$\min(K,1)$ and leaving the configuration empty otherwise. The direct
term is positive and the pair cost vanishes.

\subsection{Random partitions with a prescribed coincidence probability}

Let $r=|x-y|$. Cutting by ordinary Poisson planes at a fixed rate
$v$ leaves a pair together with probability $\exp(-vr)$. For $s<1$
the kernel $r^{-s}(1-\exp(-vr))$ has continuous extension zero on
the diagonal. For $v>0$ its two-point matrix already has a negative
eigenvalue at any two distinct sites. The centered quadratic form
argument therefore needs a different distribution of cuts.

\begin{lemma}[Mixture of plane rates]\label{Zplanes}
Let $\Omega$ be a ball of finite radius $R>0$. For each $u\geq0$
there is a random finite partition of $\Omega$ by planes with
\[
 \mathbb P(x,y\text{ belong to the same cell})=
 k_u(x,y):=\exp(-u|x-y|^s).
\]
The common refinement of independent partitions at parameters
$u_1,\ldots,u_j$ has coincidence probability $k_{u_1+\cdots+u_j}$.
\end{lemma}

\begin{proof}
Translate the center to zero. Let $\theta$ be uniform on the unit
sphere and put $c_d=\mathbb E|\theta\cdot e_1|>0$, with equal
probabilities on the two signs in dimension one. For a plane
$\theta\cdot x=b$ with independent $b$ uniform on $[-R,R]$,
the probability of separating $x,y$ equals $c_dr/(2R)$. This follows
by first taking the length of the offset interval between the
projections. With a Poisson number of such independent planes of mean
$2Rv/c_d$, the no-separation probability is $\exp(-vr)$.
Assign each plane to one of its two sides by a fixed convention.

When $s=1$ take $v=u$. For $0<s<1$, the identity
\begin{equation}\label{Zpower}
 r^s=\frac{s}{\Gamma(1-s)}
       \int_0^\infty(1-e^{-zr})\,\frac{dz}{z^{1+s}}
\end{equation}
follows by integration by parts and the defining integral of the
gamma function. To produce the random rate, use independent Poisson
samples on the intervals $[2^j,2^{j+1})$, $j\in\mathbb Z$, with
intensity
\[
 \frac{us}{\Gamma(1-s)}\,z^{-1-s}\,dz .
\]
On each interval take a Poisson number of points with mean its
intensity mass and use the normalized intensity for their locations.
Let $v$ be the sum of all sampled locations, taking $v=0$ for
$u=0$. Almost surely there are finitely many locations above one,
and the sum below one has finite expectation since
$\int_0^1 z^{-s}\,dz<\infty$. Thus $v$ is finite almost surely.
For a finite collection of intervals the Laplace transform of this
sum is the exponential of the integral of $e^{-zr}-1$ against the
intensity on those intervals. Exhausting the intervals and applying
\eqref{Zpower} gives $\mathbb E e^{-vr}=e^{-ur^s}$.

First draw $v$, then use the preceding plane construction. Each
realized partition is finite even when the mean number of planes
is infinite. Independence multiplies coincidence probabilities under
common refinement, giving the last assertion.
\end{proof}

Mixtures of tessellations also occur in the construction of kernels
from random subdivisions of space, for example in O'Reilly and Tran
\cite{ZOT}. Here only the two-point probabilities and the possibility
of independent refinement are needed.

\subsection{The diagonal contribution of a refinement}

For a measurable region $Q\subset\Omega$, let $m_Q,J_Q,D_Q,V_Q,G_Q$
refer to the law of the configuration restricted to $Q$. Its intensity
is $\mathbf{1}_Q\rho$. The restriction retains the original probability
of seeing no points in $Q$. Conditioning on a nonempty configuration
would change the intensity and invalidate the calculation below.

\begin{lemma}\label{Zstep}
For a law of bounded count in $\Omega$, refine $Q$ by an independent
partition from Lemma~\ref{Zplanes} at parameter $\delta>0$. Write
$Q'$ for the resulting children. Then
\[
 G_Q\leq \mathbb E_{\rm cut}\sum_{Q'}G_{Q'}+
                \frac{\delta}{2}m_Q .
\]
\end{lemma}

\begin{proof}
For a finite signed measure $\sigma$ the quadratic form of $k_u$
equals the expectation of the sum of the squared cell masses of
$\sigma$. Its absolute value is at most $\|\sigma\|_{\rm TV}^2$.
Consequently the kernel
\[
 W_\delta(x,y)=\int_0^\delta k_u(x,y)\,du
       =\frac{1-e^{-\delta r^s}}{r^s}\quad (r>0),
 \qquad W_\delta(x,x)=\delta
\]
has a nonnegative quadratic form, also on measures with atoms.
Apply this form to the random signed measure
$\Xi|_Q-\mathbf{1}_Q\rho\,dx$, where $\Xi$ denotes its counting measure,
and take its expectation. Writing $D_Q[W]$ and $V_Q[W]$ for the
corresponding energy terms with kernel $W$ gives
\[
 0\leq 2V_Q[W_\delta]+\delta m_Q-2D_Q[W_\delta] .
\]
All these expectations exist by boundedness of $W_\delta$ and the
count. The diagonal comes from the square of the random counting
measure. The deterministic mean has no atoms.

The difference between $D_Q$ and the expected sum of the children's
direct terms is $D_Q[W_\delta]$, since pairs separated by the cut
are precisely the lost terms. The same argument for the sums over
distinct particles gives $V_Q[W_\delta]$ as the difference of the pair
terms. Finiteness of $V$ excludes coincident particles almost surely.
Subtracting gives the assertion.
\end{proof}

The lemma holds conditionally on the previous partitions. A selected
parent depends on those partitions and on its intensity mass, both
independent of the sampled configuration. It is therefore unnecessary
to impose independence between particles or between different
restrictions of the particle law.

\subsection{How much mass still needs a cut?}

For $T>0$, introduce the increasing function of $a\geq0$
\begin{equation}\label{Zphi}
 \Phi_T(a)=
 \begin{cases}
 a^2/T,&0\leq a\leq T,\\
 2a-T,&a>T .
 \end{cases}
\end{equation}
For fixed $a$ it is nonincreasing in $T$. Extending the quadratic
branch by its tangent at $T$ lets us integrate against densities
with no global $L^2$ bound.

\begin{lemma}[Remaining mass]\label{Zheavy}
Let $\mathcal P$ be any random finite partition of $\Omega$ with
coincidence probability $k_u$, for $u>0$. Define
\[
 T(u)=\frac{K u^{1/\alpha}}{B_{d,s}},\qquad
 F(u)=\int_{\mathbb R^d}\Phi_{T(u)}(\rho(x))\,dx .
\]
For a density supported in $\Omega$,
\[
 \mathbb E_{\mathcal P}\sum_{Q\in\mathcal P}
                 m_Q\mathbf{1}_{m_Q>K}\leq F(u).
\]
Moreover,
\begin{equation}\label{Zint}
 \frac12\int_0^\infty F(u)\,du=L_{d,s}K^{-\alpha}J .
\end{equation}
\end{lemma}

\begin{proof}
Split $\rho=f+g$ into two nonnegative parts and write
$\ell_Q=\int_Q f$, $h_Q=\int_Q g$. The elementary inequality
\begin{equation}\label{Ztrunc}
 m_Q\mathbf{1}_{m_Q>K}\leq \ell_Q^2/K+2h_Q
\end{equation}
holds for every cell. Indeed it is automatic if $m_Q\leq K$.
Otherwise the difference of the right and left sides is
$(\ell_Q-K)^2/K+(m_Q-K)$. Summing over the cells and averaging,
the quadratic term before division by $K$ becomes
\[
 \mathbb E_{\mathcal P}\sum_Q\ell_Q^2
   =\iint k_u(x,y)f(x)f(y)\,dx\,dy
   \leq B_{d,s}u^{-1/\alpha}\int f^2 .
\]
For the inequality use $2f(x)f(y)\leq f(x)^2+f(y)^2$ and the radial
integral
\[
 \int_{\mathbb R^d}e^{-u|z|^s}\,dz
 =\frac{d\omega_d}{s}\Gamma(d/s)u^{-d/s}
 =B_{d,s}u^{-1/\alpha}.
\]
The resulting integrand in the bound for expected mass is
$f^2/T(u)+2(\rho-f)$. Pointwise minimization over $0\leq f\leq\rho$
gives $f=\min(\rho,T(u))$ and precisely \eqref{Zphi}. This choice
is square integrable since $f^2\leq T(u)\rho$.

To integrate at a point of density $a>0$, put
$u_a=(B_{d,s}a/K)^\alpha$. At $u=u_a v$ the threshold equals
$a v^{1/\alpha}$. Thus
\begin{align*}
 \int_0^\infty\Phi_{T(u)}(a)\,du
 &=a u_a\left(\int_0^1(2-v^{1/\alpha})\,dv
                 +\int_1^\infty v^{-1/\alpha}\,dv\right)\\
 &=a u_a\left(2-\frac{\alpha}{1+\alpha}
                       +\frac{\alpha}{1-\alpha}\right)
 =\frac{2a u_a}{1-\alpha^2}.
\end{align*}
The second integral converges because $s<d$. The result also holds
at $a=0$, with both sides zero. Tonelli's theorem proves \eqref{Zint}.
\end{proof}

\subsection{Proof of the mass estimate}

We first prove the estimate for laws of bounded count inside a ball
$\Omega$. In fact let $b\geq0$ be any bound for $G/J$ for laws of
this type with expected mass at most $K$, uniformly over all balls
and all count bounds. We show
\begin{equation}\label{Ztransfer}
 G\leq (b+L_{d,s}K^{-\alpha})J .
\end{equation}
Fix $\delta>0$ and draw independent partitions of the whole ball
with parameter $\delta$. At depth $j$ let $\mathcal P_j$ be their
full common refinement through the first $j$ draws, with
$\mathcal P_0=\{\Omega\}$. In the actual procedure we stop a cell
as soon as its intensity mass is at most $K$. All other cells
are refined by the next partition. Couple the two procedures by
using the same draws. A cell in $\mathcal P_j$ of mass greater
than $K$ has ancestors of mass greater than $K$ at every earlier
depth. Consequently the active cells at depth $j$ are exactly
the heavy cells of the full refinement $\mathcal P_j$.

Write $M_j$ for the expected total intensity mass of the active
cells. The coupling is important here. Coincidence probabilities
are immediately available for the full refinement, whereas the
partition retaining the stopped cells depends on the density.
Lemmas~\ref{Zplanes} and~\ref{Zheavy} give
\[
 M_0\leq m,\qquad M_j\leq F(j\delta)\quad (j\geq1).
\]
Apply Lemma~\ref{Zstep} at each active cell through $n$ refinement
steps and sum. The gains of intermediate cells cancel in expectation.
For the stopped cells use $G_Q\leq bJ_Q$ and sum the integrals
over disjoint regions. For active cells at depth $n$ use $G_Q\leq D_Q$.
This gives
\begin{align}
 G&\leq bJ+\frac{\delta}{2}\sum_{j=0}^{n-1}M_j
      +\frac12\iint k_{n\delta}(x,y)
                  \frac{\rho(x)\rho(y)}{|x-y|^s}\,dx\,dy .\label{Zfinite}
\end{align}
In the last term we included all cells of the full refinement,
which can only increase the sum of direct terms. The argument uses
finite sums almost surely. For each partition the sums of direct
and pair terms over disjoint cells are bounded by $D$ and $V$,
respectively, so the cancellation is integrable.

For fixed $\delta$ the last term of \eqref{Zfinite} tends to zero by
dominated convergence off the diagonal. Since $F$ is nonincreasing,
\[
 \frac{\delta}{2}\sum_{j\geq0} M_j
 \leq\frac{\delta m}{2}+\frac12\int_0^\infty F(u)\,du
 =\frac{\delta m}{2}+L_{d,s}K^{-\alpha}J .
\]
First send $n$ to infinity and then $\delta$ to zero to obtain
\eqref{Ztransfer}. No continuous-time partition process or
interchange of stopping times with an infinite refinement is required.

For a general law replace the configuration by the empty configuration
on the event $\#\Xi>n$, and on the complementary event retain just
the points in the ball of radius $n$ about zero. In this coupling the
retained counting measures increase to the original counting measure.
Their intensities increase as measures, and their densities may be
chosen increasing almost everywhere by the Radon--Nikodym theorem.
Monotone convergence applies separately to the direct term, the
pair sum and $J$. This proves \eqref{Ztransfer} for all laws.
Taking $b=C^{\rm gc}(K)$ proves \eqref{Zgc}, including finiteness
of $C^{\rm gc}$ by \eqref{Zdirect}.

\begin{remark}
The finite-depth inequality \eqref{Zfinite} also gives a quantitative
error for a truncated procedure. Indeed $e^{-n\delta r^s}r^{-s}$
has $L^q(\mathbb R^d)$ norm
\[
 \left[\frac{d\omega_d}{s}
 \Gamma\left(\frac{d-sq}{s}\right)\right]^{1/q}
 (qn\delta)^{-(d-sq)/(sq)} .
\]
This follows by the substitution $w=qn\delta r^s$ in the radial
integral of its $q$th power. As in \eqref{Zdirect}, half this norm
times $J^{2/p}$ bounds the unfinished direct term for $n\geq1$.
Thus after normalizing $J=1$ one has separate controls on the initial
charge $\delta m/2$ and the remainder at the last depth.
\end{remark}

\subsection{Two independent configurations and the count range}

We turn to the passage from a mean bound to a deterministic upper
bound on the realized count. An upper bound imposed during minimization
could forbid some of the exchanges needed in the proof. We therefore
allow all counts in the minimization.

\begin{proposition}\label{Zsupport}
Let $\rho$ be supported in a closed ball, with $0<m,J<\infty$.
Among all configuration laws of this intensity there exists a minimizer
of $V$. For any such minimizer, if counts $a,b$ both occur with
positive probability, then
\begin{equation}\label{Zcounts}
 (a-b)^2\leq a+b .
\end{equation}
For $0<s<1$ and $a+b\geq2$ the inequality is strict.
\end{proposition}

\begin{proof}
A finite competitor is obtained by taking a Poisson count of mean $m$
and independent locations of density $\rho/m$ conditional on the count.
Its pair cost equals $D$, finite by \eqref{Zdirect}. Take a minimizing
sequence with uniformly bounded cost. On a ball of diameter $A>0$
the pair cost of a configuration of size $n$ is at least
$A^{-s}n(n-1)/2$. The counts therefore have uniformly bounded second
moments.

Represent each law by a sequence of symmetric subprobability measures,
one on each Cartesian power of the closed ball, with a single state at
count zero. Each has mass equal to the probability of the corresponding
count. By weak compactness on each power and diagonal extraction we
obtain limits for all counts. The second moment bound implies uniform
control of the mass in the tail and of the expected count there.
In particular the limiting probabilities sum to one. To verify the
intensity, test against a continuous function on the ball and sum its
values over the points of the configuration. At each fixed count this
is a continuous bounded test. The tail is bounded in absolute expectation
by the supremum norm of the test times the expected count in the tail.
This proves preservation of the intensity. The pair cost, extended by
infinity at collisions, is lower semicontinuous on each power. Summing
first over finitely many counts and then increasing that cutoff proves
lower semicontinuity of the full cost and hence attainment.

Draw two independent configurations from a minimizer. With probability
one every pair in their combined list has positive distance. This follows
within each configuration from finiteness of the cost and across the
two configurations from independence and absolute continuity of the
intensity. Indeed the expected number of cross coincidences is the mass
of the diagonal under $(\rho\,dx)\otimes(\rho\,dx)$.

For each pair of realized counts, retain labels temporarily and consider
every redistribution of the pooled points between the two configurations.
With probability one no such redistribution lowers the sum of the two
costs. Otherwise choose the first minimizing redistribution in a fixed
ordering of the finitely many choices, retaining the original assignment
on ties with it. This gives a measurable rule separately on each pair
of sectors. Return either of the resulting configurations with probability
one half, independently of the points, and symmetrize its labels. The
intensity is unchanged because the sum of the two counting measures is
unchanged, and the expected cost would be strictly smaller.

Fix an outcome with counts $a,b$ and this optimality property.
Switch the configuration of each point belonging to an arbitrary
subset of the pooled list. Each pair with precisely one switched
endpoint changes its status. For a subset $S$ write $\chi_S(i,j)=1$
when it separates $i,j$, and zero otherwise. With $r_{ij}$ the
distance, optimality says
\begin{equation}\label{Zineq}
 \sum_{\rm cross}\chi_S(i,j)r_{ij}^{-s}
 \ \geq\ \sum_{\rm within}\chi_S(i,j)r_{ij}^{-s},
\end{equation}
where each sum is over unordered pairs in their original assignment.

For $s=1$ choose $S$ by one random plane as in Lemma~\ref{Zplanes}.
The separation probability is a common constant times $r_{ij}$,
so averaging cancels all denominators. For $0<s<1$ make an ordinary
Poisson plane partition with coincidence probability $e^{-zr_{ij}}$,
where $z>0$. Give each cell an independent fair binary colour and
take $S$ to be the union of the cells of the first colour. Now
\[
 \mathbb E\chi_S(i,j)=\tfrac12(1-e^{-zr_{ij}}).
\]
Average \eqref{Zineq} and integrate against
$2s z^{-1-s}\,dz/\Gamma(1-s)$. Equation~\eqref{Zpower} cancels the
denominators again. Each integrated term is finite, and there are
finitely many pairs. Either way the result is
\[
 ab\ \geq\ \binom a2+\binom b2 ,
\]
equivalent to \eqref{Zcounts}.

For strictness suppose $s<1$. For every sufficiently large $z$ the
partition isolates all points from each other with positive probability,
since the probability of a shared cell is at most
$\sum_{i<j}e^{-zr_{ij}}$. Conditional on isolation every switch pattern
has positive probability. For $a+b\geq2$ there is a redistribution of
strictly larger cost. Putting all points together costs strictly more
than splitting off one point, and the original assignment is minimal.
Thus the averaged inequality is strict for all sufficiently large $z$.
Integration proves the last assertion.
\end{proof}

\begin{corollary}\label{Zcountcap}
Every admissible law supported in a ball and having $m\leq K_N$ can
be replaced by a law with the same intensity and no larger pair cost
whose count never exceeds $N$.
\end{corollary}

\begin{proof}
The empty case is immediate. Take the minimizer of
Proposition~\ref{Zsupport}. For $b\geq 1$ define
\[
 f(b)=b+\tfrac12-\tfrac12\sqrt{8b+1}.
\]
Solving \eqref{Zcounts} for $a$ gives $a\geq f(b)$, and $f$
increases on $[1,\infty)$. Thus if any $b\geq N+1$ occurs with
positive probability, every occurring integer $a$ is at least
$\lceil f(N+1)\rceil=K_N$. Since $1\leq K_N\leq N$, the positive
probability of $b$ forces $m>K_N$, a contradiction.
\end{proof}

\begin{example}
The first values of $K_N$ and the effect of the ceiling can be checked
directly in the count inequality.
\[
\begin{array}{c|cccccccccc}
 N&1&2&3&4&5&6&7&8&9&10\\ \hline
 K_N&1&1&2&3&3&4&5&6&6&7
\end{array}
\]
For instance $N=5$ checks against $b=6$. Here $f(6)=3$, and
the pair $(3,6)$ gives equality in \eqref{Zcounts}. When $s<1$
strictness eliminates this pair, so a mean bound of four suffices
for a cap of five. More generally one may replace $K_N$ by
$\lfloor f(N+1)\rfloor+1$ for $s<1$. Indeed an offending count
$b\geq N+1$ forces $a>f(N+1)$, and the new threshold is still
at most $N$.
\end{example}

\subsection{Completion to a fixed count}

Suppose a law in a ball has mean at most $K_N$. Replace it as in
Corollary~\ref{Zcountcap}. Denote the new count by $b$ and place
$N-b$ additional particles independently and uniformly in a cube of
side $U$ whose distance from the ball is at least $U$. The cube is
fixed before observing $b$. This ensures that the added intensity is
$(N-m)U^{-d}$ throughout the cube, even when the number added depends
strongly on the original locations.

Let $G_U,J_U$ refer to the completed law after uniform relabelling,
and $G,J$ to the initial law before minimizing. Since the supports
are disjoint,
\[
 J_U=J+(N-m)^p U^{-s}.
\]
The extra direct terms are nonnegative. Cross pairs cost at most
$N^2U^{-s}$ in total. The direct energy of a uniform probability
density in the cube is at most $H_{d,s}U^{-s}$ by \eqref{Zdirect}.
A pair of independent uniform locations costs twice this energy,
so all new internal pairs together cost at most $N^2H_{d,s}U^{-s}$.
It follows that
\[
 G\leq G_U+(1+H_{d,s})N^2U^{-s}
 \leq C_N J_U+(1+H_{d,s})N^2U^{-s}.
\]
Letting $U$ tend to infinity proves $G\leq C_N J$. A general law
of mean at most $K_N$ can be restricted to increasing balls, preserving
the mean bound and giving convergence of the three terms as before.
This proves the left side of \eqref{Zsand}. Its right side follows
from the definition at fixed count.

Finally, combining \eqref{Zgc} and \eqref{Zsand} gives
\[
 C_N\leq C\leq C^{\rm gc}\leq C_N+L_{d,s}K_N^{-\alpha}.
\]
Since $K_N/N\to1$, this proves all assertions of
Theorem~\ref{Zmain}.

\begin{corollary}[Coulomb specialization]\label{Zcoul}
For the original three-dimensional constants and every $N\geq1$,
\[
 C-C_N\leq \frac98(8\pi)^{1/3}K_N^{-1/3}
          <3.30\,K_N^{-1/3}.
\]
\end{corollary}

\begin{proof}
Here $\omega_3=4\pi/3$ and $\Gamma(4)=6$, so $B_{3,1}=8\pi$.
Use $1-\alpha^2=8/9$ and $\pi<22/7$.
\end{proof}

The last estimate compares two suprema. It simplifies the choice
of a particle number when the aim is to bound the gap to a fixed-count
optimization. The proof uses an unrestricted minimizer at prescribed
intensity and takes the remote cube to infinity. Producing an explicit
rational table and a realizing law at specified precision requires
the additional discretization and realization arguments of the
preceding construction.

\section{Optimizing the mass estimate}\label{sharpsec}

We can lower the coefficient in Theorem~\ref{Zmain} without
changing the partitions or the argument for the particle number.
Keep the notation of Section~\ref{Zsection}. For $0<\alpha<1$ set
\[
 R_\alpha=\frac{1+\alpha}{2}
        \left(\frac{1+\alpha}{2\alpha}\right)^\alpha,
 \qquad L^\circ_{d,s}=R_\alpha L_{d,s}.
\]
\begin{theorem}\label{optimized}
For all $K>0$ and integers $N\ge1$,
\begin{align*}
 C-C^{\rm gc}(K)&\le L^\circ_{d,s}K^{-\alpha},\\
 C-C_N&\le L^\circ_{d,s} K_N^{-\alpha}.
\end{align*}
In three dimensions with the Coulomb interaction,
\begin{align}
 C-C_N&\le \frac34(16\pi)^{1/3}K_N^{-1/3},\label{smallprefactor}\\
 \limsup_{N\to\infty} N^{1/3}(C-C_N)
 &\le\frac34(16\pi)^{1/3}<2.77 .\nonumber
\end{align}
\end{theorem}
\begin{proof}
Allow different weights $A,b$ on the two parts of the density in
\eqref{Ztrunc}. For $1<b\le2$ put $A=b^2/(4(b-1))$. Then for any
nonnegative $\ell,h$ of sum $m$,
\begin{equation}\label{twocharge}
 m\mathbf1_{m>K}\le A\ell^2/K+b h .
\end{equation}
Indeed on the active cells subtracting $m$ on the right gives
\[
 \frac A K\left(\ell-\frac{bK}{2A}\right)^2
                 +(b-1)(m-K).
\]
The coefficient $A$ is forced at this $b$ by taking $m$ down to $K$
and $\ell=2(b-1)K/b$. This $\ell$ belongs to $[0,K]$.

The averaging argument of Lemma~\ref{Zheavy} now minimizes
\[
 \frac{A f^2}{T(u)}+b(\rho-f),\qquad 0\le f\le\rho .
\]
The minimizer clips $\rho$ at $bT(u)/(2A)$. The minimum is
exactly $(b/2)\Phi_{bT(u)/(2A)}(\rho)$.
Since $T(u)$ is proportional to $u^{1/\alpha}$, the change of
variable $w=(b/(2A))^\alpha u$ multiplies the integrated bound
in \eqref{Zint} by
\[
 R(b)=\frac b2\left(\frac{2A}{b}\right)^\alpha
     =\frac b2\left(\frac{b}{2(b-1)}\right)^\alpha .
\]
The new majorant is still nonincreasing, so the decreasing-sum
estimate and all limits in the proof of \eqref{Ztransfer} remain
valid. The logarithmic derivative of $R(b)$ is
\[
 \frac{1+\alpha}{b}-\frac{\alpha}{b-1}
 =\frac{b-1-\alpha}{b(b-1)}.
\]
It changes sign exactly at $b=1+\alpha$. Since $R(2)=1$,
the minimum is $R_\alpha<1$. For $b>2$ a pure low part of mass
just above $K$ forces $A\ge1$, so these choices are dominated
by $A=1,b=2$. Values $b\le1$ cannot work with any finite $A$,
by setting $\ell=0$ for $b<1$ or letting $\ell>0$ decrease to
zero for $b=1$. Thus this choice is optimal within \eqref{twocharge}.

Apply \eqref{Zsand} to obtain the second bound. With $d=3,s=1$
we have $B_{3,1}=8\pi$, $b=4/3$, $A=4/3$ and
$R_{1/3}=2^{4/3}/3$. Simplification gives
\eqref{smallprefactor}, using $K_N/N\to1$ and $\pi<22/7$.
\end{proof}

\subsection{A smaller table at the same precision}

For the original Coulomb problem one may run a separate version of
the rule with
\[
 K'=(3/e)^3,\qquad T'=B(K'),
\]
using the finite envelope \eqref{Xeq:cap}, and recomputing all
dependent lengths, meshes and denominators. Denote its answer by
$A'(e)$. Then
\begin{equation}\label{smalltable}
 A'(e)-2e\le C_{T'}\le C\le A'(e)+5e .
\end{equation}
To see this, use the optimized expected-mass estimate in place of
Section~\ref{main2}. Its loss is at most $(2.77/3)e<e$. Within a
mass class take bounded count and support first. The single-scale
diameter argument still uses the six caps of Section~\ref{main2}.
After discretization apply Theorem~\ref{Xthm:envelope} to the
actual grid law. This gives the requested cap at its mean mass,
hence also at $K'$ by monotonicity. All subsequent estimates use
only the common cap, $K'\ge1$, $T'\ge K'$ and the defining
relations for the parameters. In particular the rounding and
padding errors use the new $H$ and $j_0$. This proves the upper
bound for bounded laws and then the general one by exhaustion.
The recovery proof works for the new table without any localization.
This proves \eqref{smalltable}.

In this version the number of particles satisfies
\[
 T'=27e^{-3}+O(e^{-3/2}).
\]
For example, at $e=1/2$ we have $K'=216$, $a_{K'}=215$ and
$d_0(215)=21$, giving $T'=236$. This example illustrates the
count reduction only. Its error allowance is far too large to infer
a useful numerical estimate of the Coulomb constant.

\section{Strictness for the Coulomb interaction}\label{strictsec}

Goel \cite[Theorem 1]{Goel} proves the strict count inequality
below in a more general Coulomb setting, including measures which
need not have densities. For integers the slack in \eqref{Zcounts}
is even, so strictness is equivalent to a saving of at least two.
Here we give a proof specialized to absolutely continuous intensities
and use it to sharpen the finite-count estimate.

In the Coulomb case an affine plane can realize far fewer partitions
of a large point set than arbitrary binary colouring. Nevertheless
the equality case in the averaged count estimate can be excluded.
The useful fact is that the two configurations are independent, even
if the points within each configuration are strongly dependent.

\begin{proposition}\label{strictcount}
Under the assumptions of Proposition~\ref{Zsupport}, take $s=1$
and $d\ge2$. Every two occurring counts with $a+b\ge2$ satisfy
\[
                 (a-b)^2<a+b.
\]
Consequently the upper count threshold in \eqref{Zsand} can be
improved to
\[
 K_N^+=1+\left\lfloor N+\tfrac32-\tfrac12\sqrt{8N+9}\right\rfloor.
\]
In particular all estimates of Theorem~\ref{optimized} involving
$K_N$ hold also with $K_N^+$.
\end{proposition}

\begin{proof}
The non-strict inequality already excludes a zero count paired with
a count of at least two. Condition the two independent draws on
positive counts $a,b$ of positive probabilities. Their conditional
intensities remain absolutely continuous, since each is dominated by
the original intensity divided by the corresponding count probability.
Draws in these two sectors remain independent of one another.

Almost surely no affine line through a point of the first draw and
a point of the second contains a third point of the pooled list.
In fact, condition on the first draw and take the finite union of
the lines determined by its distinct pairs. This set has zero
Lebesgue measure. The expected number of points of the second draw
on it is zero. Reverse the draws to exclude the other possibility.
The argument does not exclude collinear triples within one draw,
which cause no problem.

Fix a realization satisfying this property and the two-copy
optimality from Proposition~\ref{Zsupport}. Write $\Delta(S)$ for
the left side of \eqref{Zineq} minus its right side. It is
nonnegative for every switch. If $(a-b)^2=a+b$, the average of
$\Delta$ over the plane cuts is zero. Every switch pattern realized
by a strict affine separation of the finite list has an open set
of realizing planes, hence positive measure. We can enlarge the
enclosing ball before drawing planes to put all relevant offsets
strictly inside their allowed range. Thus $\Delta$ vanishes on all
these patterns.

Choose one point $x$ of the first draw and one point $y$ of the
second. There is an affine hyperplane through $x,y$ containing no
other point. In dimension two use their line. In higher dimensions
choose a normal perpendicular to $x-y$ outside the finitely many
proper subspaces imposed by the other points. Write $S$ for the
points strictly on the positive side. Small affine perturbations
can prescribe either strict sign independently at $x$ and $y$.
Indeed the affine functions $1$ and $z\mapsto (x-y)\cdot z$ give
two independent evaluations there. A sufficiently small perturbation
preserves all the remaining signs. Normalization of the normal does
not change the pattern.

It follows that all four terms on the left below vanish. Yet the
pairwise expression for $\Delta$ gives
\[
 \Delta(S\cup\{x\})+\Delta(S\cup\{y\})
  -\Delta(S)-\Delta(S\cup\{x,y\})=\frac{2}{|x-y|}.
\]
Every term depending on at most one of the two choices cancels.
The pair $x,y$ is crossing in the initial assignment and is
separated in the first two patterns alone. The positive right side
is a contradiction.

Finally the argument of Corollary~\ref{Zcountcap} now forces
$a>f(N+1)$ if $b\ge N+1$ occurs, with the same function $f$ used
there. The improved integer threshold follows, and the completion
argument is unchanged.
\end{proof}

\begin{corollary}
For $s=1$ in dimension $d\ge2$, a compactly supported absolutely
continuous intensity of mass two with finite $J$ has only
two-particle minimizers in the grand-canonical problem. Also
$C^{\rm gc}(2)=C_2$.
\end{corollary}
\begin{proof}
For $N=2$ the expression inside the floor is one, so $K_2^+=2$.
A count bounded by two and of mean two is constant. Apply the
improved sandwich for the claim about suprema.
\end{proof}

This refinement affects an infinite sequence of thresholds. Writing
$8N+9=(2j+1)^2$ gives $N=j(j+1)/2-1$ for $j\ge2$.
At exactly these positive integers $K_N^+=K_N+1$.
The leading asymptotic coefficient is unchanged. The proof uses
absolute continuity only to rule out a third point on each mixed
line and to prevent coincidences. Arbitrary atomic intensities do
not admit that argument.

\section{Smooth recovery with a kinetic energy estimate}\label{Ysec:recovery}

The optimality construction gives a probability law. How much of its gain survives if the law must be the square of a smooth, compactly supported, real antisymmetric function? For example, the random shifts of particles control the Coulomb singularity, but a bound on the expected pair cost by itself gives no regularity of the square root of the joint density. We give a quantitative passage to such wave functions. The number of particles stays fixed throughout this passage.

For $X=(x_1,\ldots,x_N)\in(\mathbb R^3)^N$, let
\[
 \mathcal K(\Psi)=\sum_{i=1}^N\int|\nabla_{x_i}\Psi(X)|^2\,dX,
 \qquad P_\Psi(dX)=|\Psi(X)|^2\,dX .
\]
We impose $\|\Psi\|_2=1$. Write $J_\Psi,D_\Psi,V_\Psi,G_\Psi$ for the functionals of $P_\Psi$ in the normalization of the paper. In particular the intensity has integral $N$. There is no factor of $1/2$ in $\mathcal K$ here. Under the dilation
\[
 \Psi_a(X)=a^{-3N/2}\Psi(X/a),\qquad a>0,
\]
the Coulomb quantities and $J$ scale by $a^{-1}$ and the kinetic energy by $a^{-2}$. Thus $\mathcal K/J^2$ measures the cost of regularity independently of the unit of length.

The distinction between a free and a prescribed intensity is important. The semiclassical constrained search for a specified density requires delicate marginal corrections. For related results see Bindini and De Pascale \cite{YBDP}, Cotar, Friesecke and Kl\"uppelberg \cite{YCFK}, Lewin \cite{YLewin} for mixed fermionic states, and Bindini \cite{YBindini} for a Sobolev regularization of plans with fixed marginals. We allow the intensity to vary. We estimate its effect on the two functionals $D$ and $J$ directly. Our antisymmetric multiplier uses the product of odd functions of projected differences from \cite[Section 3]{YCFK}. Choosing the direction by averaging, and introducing an interval on which the odd function vanishes, permit a kinetic estimate in terms of the original pair cost.

\begin{theorem}[Recovery with a prescribed error]\label{Ythm:recover}
Let $P$ be a symmetric probability law supported in $E^N$ for a compact set $E\subset\mathbb R^3$. Suppose $P$ has finite terms,
$0<J\le 2$ and $G\ge0$. For $0<\varepsilon\le1/2$ set
\begin{equation}\label{Yeq:scales}
 r=(\varepsilon/128)^2,\qquad
 \delta=\frac{\varepsilon r^{1/4}}{8192 N^{5/3}} .
\end{equation}
There exist a unit vector $\omega$ and a normalized real antisymmetric
$\Psi\in C_c^\infty((\mathbb R^3)^N)$ such that each particle lies within distance $r$ of $E$ on the support, and
\[
 |\omega\cdot(x_i-x_j)|\ge\delta\quad (i\ne j)
 \qquad\text{on }\operatorname{supp}\Psi .
\]
The kinetic energy satisfies
\begin{equation}\label{Yeq:kinetic}
 \mathcal K(\Psi)\le
 4\left(\frac{300 N}{r^2}+\frac{384N^{2/3}}{\delta}\right).
\end{equation}
For some $1/2\le Z\le 1$ independent of $\lambda$, we have, simultaneously for all $\lambda\ge0$,
\begin{equation}\label{Yeq:margin}
 Z^2(G_\Psi-\lambda J_\Psi)
 \ \ge\ G-\lambda J-\varepsilon/8 .
\end{equation}
The same conclusions hold for a nonnegative symmetric wave function with the same square.
\end{theorem}

The margin in \eqref{Yeq:margin} is additive in the units fixed by $J\le2$. When the original margin is positive by more than $\varepsilon/8$, the estimate preserves a strict inequality for the quotient. This form will allow us to use the slack in the rational table construction without estimating a relative error in each term separately.

\subsection{Smooth square roots after mixing}

We use a radial probability density
\[
 \kappa(z)=c_0
 \begin{cases}
 \exp\big(-1/(1-|z|^2)\big),& |z|<1,\\
 0,& |z|\ge1,
 \end{cases}
 \qquad \kappa_r(z)=r^{-3}\kappa(z/r).
\]
The normalization constant obeys $c_0\le12$, by integrating over the ball of radius $1/2$. Direct differentiation gives
\[
 I_\kappa:=\int|\nabla\sqrt{\kappa}|^2
 =c_0\int_{|z|<1}\frac{|z|^2 \exp(-1/(1-|z|^2))}{(1-|z|^2)^4}\,dz
 \le 300.
\]
Indeed $\sup_{u\ge1}u^4\exp(-u)=4^4\exp(-4)<5$. Define
\[
 B_r(X)=\prod_{i=1}^N \kappa_r(x_i),
 \qquad q(X)=\int B_r(X-Y)\,dP(Y).
\]
This adds independent radial displacements. The probability density $q$ is symmetric and smooth. The following additional smoothness at zeros is useful when the support of $P$ has an irregular boundary.

\begin{lemma}\label{Ylem:root}
The function $\phi=\sqrt q$ belongs to $C_c^\infty((\mathbb R^3)^N)$ and
\[
 \mathcal K(\phi)\le N I_\kappa/r^2 .
\]
All its derivatives vanish at each zero of $q$.
\end{lemma}
\begin{proof}
For every multi-index $\alpha$ and every $0<\theta<1$ there is a finite number $c_{\alpha,\theta,r,N}$ such that
\[
 |\partial^\alpha B_r|\le c_{\alpha,\theta,r,N} B_r^{1-\theta}.
\]
Inside a ball, differentiating a factor gives the factor times a polynomial in its coordinates and in $(1-|z|^2)^{-1}$ in rescaled variables. Any positive power of the exponential absorbs such a polynomial. Extension through the boundary by zero therefore has derivatives of all orders. Products give the stated estimate. Since $P$ has mass one, differentiation and concavity give
\[
 |\partial^\alpha q|\le c_{\alpha,\theta,r,N} q^{1-\theta}.
\]
At a positive point each term of a derivative of $\sqrt q$ of order $k\ge1$ is a multiple of
\[
 q^{1/2-j}\prod_{\nu=1}^j \partial^{\alpha_\nu}q,
 \qquad 1\le j\le k,\quad
 \sum_\nu|\alpha_\nu|=k,\quad |\alpha_\nu|\ge1.
\]
Taking $\theta=1/(4k)$ bounds the term by a constant times $q^{1/4}$ near zeros. All derivatives of $q$ vanish on its zero set by the previous inequality. At a zero $X_0$ Taylor's formula hence gives $q(X)=O(|X-X_0|^m)$ for every $m$. The extensions by zero of the displayed derivatives are consequently differentiable there with zero derivative, by taking $m>4$. Induction starting with $\sqrt q$ proves smoothness. Compact support follows from the support of $P$.

For the kinetic estimate use the full gradient in $3N$ variables. At positive points Cauchy--Schwarz gives
\[
 |\nabla\phi(X)|^2
 =\frac{\left|\int\sqrt{B_r(X-Y)}\nabla\sqrt{B_r(X-Y)}\,dP(Y)\right|^2}{q(X)}
 \le\int|\nabla\sqrt{B_r(X-Y)}|^2\,dP(Y).
\]
The inequality holds at zeros as well. Integrating and separating the factors in $B_r$ gives the result. In particular the large constants used to prove smoothness have disappeared from the quantitative estimate.
\end{proof}

\subsection{The energetic cost of the radial displacement}

Denote the intensity and functionals of $q\,dX$ by $\rho_r,J_r,D_r,V_r$. Its intensity is $\rho_r=\kappa_r*\rho$, so $J_r\le J$ by Jensen's inequality. Conditional on each displacement radius, averaging the inverse distance over a sphere replaces $1/d$ by $1/\max(d,\text{radius})$. Two such independent averages can only decrease the kernel and leave it unchanged if $d\ge2r$. Integration over the radii gives
\[
 V_r\le V,\qquad 0\le D-D_r\le 2\sqrt{2r}\,J^{3/2}
 \le 8\sqrt r=\varepsilon/16 .
\]
Here the direct term uses the short-distance estimate from the proof of the finite rule. No modulus of continuity of the input density enters.

The cost of discarding configurations later depends on the potential of the smoothed density. For $k(x)=|x|^{-1}$,
\[
 (k*\kappa_r)(x)\le\min\big(|x|^{-1},80/r\big).
\]
The first estimate again follows by spherical averaging. For the other, split the integral at distance $r$ from $x$. The inner part is bounded by $12r^{-3}\,2\pi r^2$ and the outer part by $1/r$. Integrating the fourth power of the minimum gives
\[
 \|k*\kappa_r\|_4^4
 \le 4\pi\left(\frac{80}{3r}+\frac{80}{r}\right)
 \le \frac{1600}{r}.
\]
Consequently
\begin{equation}\label{Yeq:potential}
 \|k*\rho_r\|_\infty
 \le \|k*\kappa_r\|_4\,\|\rho\|_{4/3}
 \le16 r^{-1/4}.
\end{equation}
This estimate uses $J\le2$. A pointwise estimate of order $N/r$ obtained from total mass alone would enlarge the kinetic bound considerably.

\subsection{A direction with few close projections}

For a direction $\omega\in S^2$ write $t_i=\omega\cdot x_i$, and for $b>0$ let
\[
 H_b(\omega,X)=\sum_{i<j}\mathbf 1_{\{|t_i-t_j|\le b\}} .
\]
When $\omega$ is uniform on the sphere, the projection of a fixed vector of length $d>0$ has the uniform law on $[-d,d]$. This is the same elementary projection law as in the plane cuts. Here it controls the number of pairs that would have to be suppressed in order to change sign smoothly upon exchanging labels. Since $q$ has a density, the coincident configurations form a null set. Tonelli's theorem gives
\[
 \mathbb E_\omega\int H_b(\omega,X)q(X)\,dX
 \le b V_r\le b D\le 6b N^{2/3}.
\]
The second inequality follows from $G\ge0$ and $V_r\le V$, and the last from $D\le3N^{2/3}J$. In particular we can choose a direction satisfying
\begin{equation}\label{Yeq:direction}
 \int H_{2\delta}(\omega,X)q(X)\,dX
 \le 24\delta N^{2/3}.
\end{equation}

There is room to discretize the direction. Suppose the diameter of the closed $r$-neighborhood of $E$ is at most $R>0$. Take a finite net of directions on the sphere of Euclidean mesh at most $\delta/R$. At some direction the integral with $b=3\delta$ is at most $18\delta N^{2/3}$. Replacing this direction by a net point changes every projected difference by at most $\delta$ on the support of $q$. Thus the integral with $b=2\delta$ at that net point is at most $18\delta N^{2/3}$. For a concrete finite list, normalize the nonzero points of the lattice $M^{-1}\mathbb Z^3$ in $[-1,1]^3$ with $M\ge 2+2R/\delta$ an integer. Rounding a unit vector first costs at most $\sqrt3/(2M)$, and normalization at most as much again. The difference between 18 and 24 permits inexact evaluation of the integrals. For the compact table laws this is also an effective choice if one wants to specify the wave function beyond an existence assertion. To see this, replace the indicator of $[-2\delta,2\delta]$ by a piecewise linear upper approximation supported on the interval enlarged by a width $w>0$ at each end. Conditional on the original configuration and all displacements except one of the two in the pair, the remaining projected displacement has density bounded by $12\pi/r$ by the area of a cross section of its support. The aggregate excess in the expected count is therefore at most $24\pi w\binom N2/r$. Choose $w$ so that this is at most $\delta N^{2/3}$. For each direction it suffices to evaluate the continuous upper approximation with absolute error at most $\delta N^{2/3}$ and minimize the computed values. The resulting true count is at most $(18+1+2)\delta N^{2/3}$.

All these continuous integrals for a given table can be approximated by ordinary quadrature. The law is a finite mixture of products of uniform cube variables, independent sphere variables and the bumps $\kappa_r$. For the sphere use a uniform height in $[-1,1]$ and a uniform longitude. The factor $\sqrt{1-z^2}$ in this parametrization has modulus bounded by $\sqrt{2|z-z'|}$. The bump before normalization has bounded derivative by the same exponential estimate used for $I_\kappa$, and its integral has a positive explicit lower bound. Together with the slopes $1/w$ in the continuous upper approximation, these bounds give a modulus for Riemann sums on compact boxes. This selection of a direction is separate from the rational calculation of $A(e)$.

\subsection{A signed cutoff and its gradient}

Choose a smooth odd function $\chi$ on the line, bounded by one in absolute value, such that
\[
 \chi(t)=0\quad (|t|\le1),\qquad
 \chi(t)=\operatorname{sgn}(t)\quad (|t|\ge2),\qquad
 |\chi'|\le2 .
\]
For instance, convolve the function $2\mathbf 1_{[5/4,7/4]}$ with a nonnegative smooth probability bump of radius $1/8$. Use the integral from zero to $t$ of the resulting function on the positive half-line, followed by odd extension. This choice has $\chi\ge0$ on the positive half-line and $|\chi|$ is smooth. Fix a direction as in \eqref{Yeq:direction} and put
\[
 S(X)=\prod_{i<j}\chi\left(\frac{t_i-t_j}{\delta}\right),
 \qquad Z=\int S^2q .
\]
An adjacent interchange reverses the corresponding factor by oddness and permutes the others, so $S$ is antisymmetric. An empty product equals one. The support of $S$ is contained in the region where all projected separations are at least $\delta$. Outside the region $H_{2\delta}>0$ its square equals one. Therefore
\begin{equation}\label{Yeq:bad}
 0\le1-Z\le \int H_{2\delta}q\le24\delta N^{2/3}<1/2 .
\end{equation}

A direct sum over all other particles in each derivative would cost an extra factor of $N$ in the square. The zero interval of $\chi$ avoids this loss.

\begin{lemma}\label{Ylem:neighbors}
The multiplier satisfies the pointwise bound
\[
 \sum_{i=1}^N|\nabla_{x_i} S|^2\le
 16\delta^{-2}H_{2\delta}(\omega,X).
\]
\end{lemma}
\begin{proof}
If any gap is at most $\delta$, the factor for that pair and its first derivative both vanish. The product has zero gradient there. Otherwise all gaps exceed $\delta$. For a fixed index $i$, on each side of $t_i$ there is at most one projected position at distance at most $2\delta$. Indeed two on the same side would lie in an interval of length $\delta$. Thus at most two terms in the derivative with respect to $x_i$ can contribute. Each has norm at most $2/\delta$, and the squared norm of their sum is at most twice the sum of their squares. Each unordered close pair is counted twice on summing over $i$, giving the bound.
\end{proof}

Set $\Psi=Z^{-1/2}S\phi$. By Lemma~\ref{Ylem:root}, this is a smooth compactly supported wave function. It is real, normalized and antisymmetric. Replacing $\chi$ by $|\chi|$ in every factor gives the nonnegative symmetric wave function with the same square and the same gradient estimate. Combining Lemma~\ref{Ylem:neighbors} with \eqref{Yeq:direction} gives
\[
 \int q|\nabla S|^2\le384N^{2/3}/\delta .
\]
The product rule, $|S|\le1$ and $Z\ge1/2$ imply
\[
 \mathcal K(\Psi)\le
 \frac{2}{Z}\left(\mathcal K(\phi)+\int q|\nabla S|^2\right),
\]
which proves \eqref{Yeq:kinetic}.

\subsection{Normalization of the three energy terms}

To finish the proof of Theorem~\ref{Ythm:recover}, use the subprobability density $S^2q$ first. Give its intensity and its three functionals a tilde. Thus the intensity $\widetilde\rho$ is the expectation of the counting measure against this subprobability, and $\widetilde V$ is the integral of the pair cost without a normalizing denominator. Then
\[
 0\le\widetilde\rho\le\rho_r,\qquad
 \int(\rho_r-\widetilde\rho)=N(1-Z),\qquad
 \widetilde V\le V_r,\qquad \widetilde J\le J_r .
\]
Writing the difference of the two direct energies as a bilinear pairing yields
\begin{align*}
 D_r-\widetilde D
 &=\frac12\int(\rho_r-\widetilde\rho)
               \big(k*(\rho_r+\widetilde\rho)\big)\\
 &\le N(1-Z)\|k*\rho_r\|_\infty\\
 &\le 384 N^{5/3}\delta r^{-1/4}\le\varepsilon/16 .
\end{align*}
We used \eqref{Yeq:potential}, \eqref{Yeq:bad} and the definition of $\delta$. In particular $D-\widetilde D\le\varepsilon/8$.

Dividing the subprobability by $Z$ multiplies $D$ by $Z^{-2}$, $V$ by $Z^{-1}$ and $J$ by $Z^{-4/3}$. The signs of the terms matter. For $\lambda\ge0$,
\begin{align*}
 Z^2(G_\Psi-\lambda J_\Psi)
 &=\widetilde D-Z\widetilde V-\lambda Z^{2/3}\widetilde J\\
 &\ge D-\varepsilon/8-V-\lambda J .
\end{align*}
This proves \eqref{Yeq:margin} and completes the proof. In particular we never require a bound on the relative change of $V$ on a small exceptional set. Removing configurations decreases the unnormalized pair cost, which has the favorable sign.

\section{Consequences for pure states and energy budgets}\label{Ysec:consequences}

\subsection{Using the slack in the table}

\begin{theorem}[Smooth fixed-count witnesses]\label{Ythm:table}
Let $e=2^{-p}$, $p\ge1$, and use the rational rule of this paper with $N=T=3K$. There are normalized real antisymmetric functions $\Psi\in C_c^\infty((\mathbb R^3)^N)$ with
\[
 \frac{G_\Psi}{J_\Psi}\ge A(e)-2e\ge C-7e,
 \qquad
 \frac{\mathcal K(\Psi)}{J_\Psi^2}=O(e^{-17/2}) .
\]
Their squares are symmetric smooth probability densities supported away from every pair diagonal. The constants in the kinetic bound can be taken explicitly as in the proof. One can impose $J_\Psi=1$ by dilation.
\end{theorem}
\begin{proof}
First suppose $A(e)>2e$ and put $\lambda=A(e)-2e$. Take a maximizing table, with starred and rounded quantities as before. The displacement and distant cube construction, before any further smoothing, gave
\begin{align*}
 G_{\rm tot}-\lambda J_{\rm tot}
 &\ge (3e/4)J_*-(4+3K)T^2/U\\
 &\ge (3/4-7/32)eJ_*\ge (e/2)J_* .
\end{align*}
Here $U=32KT^2/(e j_0)$, $K\ge1$ and $j_0\le J_*$. The bound on the denominator of this law is
\[
 J_{\rm tot}\le J_*+T^2/U
 \le (1+e/(32K))J_* .
\]
The rational number $J^+$ satisfies
\[
 J_*\le J^+\le J_*+e j_0/(12K)\le(13/12)J_*.
\]
Dilate all positions by $J^+$ and denote the resulting law by $P$. It is compactly supported, for the original table, the sphere displacements and the added particles all have bounded support. The preceding estimates give
\[
 J\le2,\qquad G-\lambda J\ge6e/13 .
\]
In particular no small lower bound on $J_*$ enters the choice of smoothing radius. The scaling factor is available from the rational computation before evaluating any integral of the displaced law.

Apply Theorem~\ref{Ythm:recover} with $\varepsilon=e$. Because $Z\le1$ and $6/13-1/8>1/4$, the resulting state satisfies
\[
 G_\Psi-\lambda J_\Psi\ge e/4 .
\]
The upper estimate $C\le A(e)+5e$ now supplies a lower bound on the final denominator. Indeed,
\[
 e/4\le (C-\lambda)J_\Psi\le7eJ_\Psi,
 \qquad J_\Psi\ge1/28 .
\]
This is the step that keeps the cost of the normalization $J_\Psi=1$ uniformly bounded. In particular \eqref{Yeq:kinetic} gives
\begin{equation}\label{Yeq:explicit}
 \frac{\mathcal K(\Psi)}{J_\Psi^2}
 \le 4\cdot28^2
 \left(300\cdot128^4 N e^{-4}
 +384\cdot8192\sqrt{128}\,N^{7/3} e^{-3/2}\right).
\end{equation}
Since $N=3\cdot20000^3 e^{-3}$, the two powers of $e$ on the right after substitution are $-7$ and $-17/2$.

If $A(e)\le2e$, let $\varphi_i$ be translates of $\sqrt\kappa$ centered at $(4i,0,0)$ for $1\le i\le N$. The normalized determinant
\[
 \Psi(X)=(N!)^{-1/2}\det[\varphi_i(x_j)]_{i,j=1}^N
\]
has pairwise disjoint one-particle supports in the following sense. Each configuration on its support has exactly one particle in each of the disjoint closed unit balls. Distinct permutation terms have disjoint supports even after differentiation. Its square is therefore the symmetrization of the product of the one-particle densities, and $\mathcal K(\Psi)=N I_\kappa$. Every cross interaction between distinct balls occurs once in $D$ and once in $V$, so $G_\Psi=N D(\kappa)>0$, where $D(\kappa)$ is the self-energy of one bump. Also $J_\Psi=N\int\kappa^{4/3}\ge N(3/(4\pi))^{1/3}\ge N/2$ by H\"older. Hence $\mathcal K(\Psi)/J_\Psi^2\le1200/N$. This suffices for both claims in this case.
\end{proof}

The general multiplier construction allows correlations well beyond a determinant. The determinant above treats only the branch with nonpositive target lower bound. The distinction matters for the smaller upper bounds on Hartree--Fock exchange in \cite{LLS}. A real antisymmetric spatial wave function can also be given a fixed common spin state for all the particles without changing any of the three spatial energy terms.

\subsection{Equality of sharp constants at every particle number}

The same construction works for a fixed $N$ even when a near maximizer has no known relation to a rational table. This gives a bound on the kinetic cost for approximating $C_N$ itself.

\begin{corollary}\label{Ycor:fixed}
For each $N\ge1$ the supremum $C_N$ is unchanged if the laws are required to be squares of normalized, smooth, compactly supported real antisymmetric wave functions whose supports avoid all pair diagonals. The same holds for symmetric wave functions with these regularity and support conditions. More precisely, for $0<\varepsilon\le1/8$ there are such states, with $J_\Psi=1$, satisfying
\begin{align*}
 G_\Psi &\ge C_N-\varepsilon,\\
 \mathcal K(\Psi)&\le
 16\left(300\cdot128^4 N\varepsilon^{-4}
  +384\cdot8192\sqrt{128}\,N^{7/3}\varepsilon^{-3/2}\right).
\end{align*}
\end{corollary}
\begin{proof}
For a one-particle uniform law on a unit cube, $J=1$ and the direct energy is at least $1/(2\sqrt3)$ by the diameter bound. Monotonicity by distant particles gives $C_N\ge1/(2\sqrt3)>1/4$.

We verify that compact support can be imposed with arbitrarily small loss at fixed $N$. For an admissible probability law $P$, let $P_R^0$ be its restriction to the event that \emph{all} $N$ particles lie in the closed ball of radius $R$. This gives a subprobability of mass $z_R\uparrow1$. Its intensity is dominated by the original intensity and increases to it as a measure. Taking integer $R$ we may choose versions of the densities increasing almost everywhere, by monotonicity and uniqueness of Radon--Nikodym derivatives. The limits of the unnormalized $D,J,V$ are their original values by monotone convergence, for $V$ directly in configuration space. Normalization introduces only the factors $z_R^{-2},z_R^{-4/3},z_R^{-1}$, respectively, which tend to one. The ratio therefore converges as well.

Choose a compactly supported law with ratio at least $C_N-\varepsilon/8$ and dilate by its own $J$ to give $J=1$. In these units $G>0$. Put $\lambda=C_N-\varepsilon>0$. Theorem~\ref{Ythm:recover} gives
\[
 Z^2(G_\Psi-\lambda J_\Psi)\ge 3\varepsilon/4 .
\]
Since $G_\Psi\le C_NJ_\Psi$, this implies $J_\Psi\ge3/4$. A final dilation by $J_\Psi$ therefore multiplies the kinetic energy by at most $16/9<4$. Substituting \eqref{Yeq:scales} in \eqref{Yeq:kinetic} proves the stated estimate. Conversely every state in the restricted class defines an admissible law. Letting $\varepsilon$ decrease to zero proves equality of the suprema.
\end{proof}

This argument changes the density at two distinct steps, convolution and removal of configurations with close projections. The conclusion concerns optimizations in which $J$ may be normalized by scaling. It gives no approximation at a prescribed spatial density. In particular it leaves open whether a particular extremal probability law can be the square of a wave function in a given regularity class.

\subsection{A scale-invariant kinetic constraint}

We close with two quantitative formulations of sharpness. Let $\mathcal F$ be the union over $N\ge1$ of the normalized real antisymmetric smooth compactly supported states above with support away from the pair diagonals. Define
\[
 \begin{split}
 C_{\rm kin}(B)
 &=\sup\{G_\Psi/J_\Psi:\ \Psi\in\mathcal F,\
                     \mathcal K(\Psi)\le B J_\Psi^2\},\\
 C_{\rm pen}(\tau)
 &=\sup_{\Psi\in\mathcal F}
       \left(\frac{G_\Psi}{J_\Psi}
                  -\tau\frac{\mathcal K(\Psi)}{J_\Psi^2}\right).
 \end{split}
\]
Only large $B$ and small positive $\tau$ are needed. Equivalently restrict to $J_\Psi=1$ in both suprema. Fixing this scale prevents arbitrary dilation from eliminating the kinetic cost.

\begin{corollary}\label{Ycor:budget}
As $B$ tends to infinity and $\tau$ decreases to zero,
\[
 0\le C-C_{\rm kin}(B)=O(B^{-2/17}),
 \qquad 0\le C-C_{\rm pen}(\tau)=O(\tau^{2/19}).
\]
In the first estimate one can use $O(B^{6/17})$ particles and in the second $O(\tau^{-6/19})$ particles to reach the indicated errors.
\end{corollary}
\begin{proof}
By Theorem~\ref{Ythm:table} there is a constant $B_0\ge1$ such that for every dyadic $e=2^{-p}$, $p\ge1$, the error is at most $7e$ and the kinetic quotient at most $B_0e^{-17/2}$. One can use the sum of the coefficients in \eqref{Yeq:explicit} after substituting $N=3\cdot20000^3e^{-3}$, increased by $1200$. For large $B$, choose a dyadic $e$ in
\[
 [(B_0/B)^{2/17},\,2(B_0/B)^{2/17}).
\]
Then the kinetic constraint holds and the error is at most $14(B_0/B)^{2/17}$. For small $\tau$ use a dyadic $e$ in
\[
 [(B_0\tau)^{2/19},\,2(B_0\tau)^{2/19}).
\]
The penalty is at most $B_0\tau e^{-17/2}\le e$, so the total error is at most $8e$. The particle counts follow from $N=3\cdot20000^3 e^{-3}$. The two upper bounds by $C$ follow from the defining inequality and nonnegativity of the kinetic energy.
\end{proof}

These exponents record the costs of the particular regularization and the available particle-number bound. There is no matching lower estimate here for the deterioration caused by the kinetic constraint. In particular the penalty is a scale-normalized optimization over all intensities, and its rate has no asserted interpretation as a fixed-density semiclassical expansion.

\section*{Scope and research provenance}
\addcontentsline{toc}{section}{Scope and research provenance}

The rational intervals determine a real number in the sense of
effective approximation. Their proof supplies a universal inequality
and a sequence of witnesses. A closed expression in familiar
constants, the structure of large optimizers and a matching lower
bound on the finite-count gap remain outside these results. The
sharpness examples for finite cut metrics allow variation of the
metric and therefore cannot establish a spatial structure for
Coulomb optimizers.

David Ganz directed the project and supplied the underlying research
notes. OpenAI Codex assisted with mathematical development, the
comparison with prior work, drafting and internal checks. The
small enumerations in Section~\ref{Xsec:sharp} use integer arithmetic.
They test the pair-counting and exchange formulas. No full precision
table was enumerated. The analytic proofs have not been independently
refereed or formally verified.

\phantomsection
\addcontentsline{toc}{section}{References}

\begingroup\small\linespread{1.06}\selectfont
\endgroup
\end{document}